\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={A quadratic threshold for prime counts with grouped moduli},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ph}{\varphi}
\newcommand{\E}{\mathbb E}
\newcommand{\st}{\mathop{\sum}\nolimits^{*}}
\newcommand{\BP}{\mathcal P}
\newcommand{\OO}{\mathcal O}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\lp}{\log^+}
\newcommand{\cA}{\mathcal A}
\newcommand{\cD}{\mathcal D}
\newcommand{\cT}{\mathcal T}
\newcommand{\cG}{\mathcal G}
\newcommand{\cI}{\mathcal I}
\newcommand{\cU}{\mathcal U}
\newcommand{\df}{\mathfrak d_X}
\newcommand{\ca}{\mathfrak c_a}
\newcommand{\cW}{\mathcal W}
\newcommand{\psir}{\Psi}
\newcommand{\normt}[1]{\left\|#1\right\|_{*}}
\makeatletter
\renewcommand*\l@section{\vskip4.4pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries A quadratic threshold for prime counts\\[3pt]
with grouped moduli\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $a$ be a fixed nonzero integer, $X^{0.49}\le Q\le X$
and $M=X/Q$. Consider the points $(q,p)$ with
$Q<q\le 2Q$, $(q,a)=1$, $a<p\le X$ prime and
$p\equiv a\bmod q$. At each modulus the reference measure
counts all primes up to $X$ with weight $1/\ph(q)$.
We group the moduli by keeping all their prime factors
apart from a bounded number of selected small primes.
Within each group we maximize the sum of absolute
discrepancies over families of at most $R$ disjoint
rectangles in the two coordinates. For fixed $H,\delta>0$
we can choose the grouping so that for $1\le R\le(\log X)^H$
the total over all groups is $o(\pi(X))$ if and only
if $R=o(M^2)$. For $1\le V=M/\sqrt R\le(\log X)^{1/2-\delta}$
we obtain the order $\pi(X)/V$ up to a factor
$O((1+\log V)^5)$. The upper bound is uniform
for multiplicative weights of modulus at most one on
the moduli.

For $R=1$ and $M=(\log X)^{3/4}$,
the exceptional moduli kept separately determine
the leading term, which we evaluate. We also estimate
the total discrepancy over
$X\exp(-(\log X)^{1-\eta})<q\le X$ to within $O(\pi(X))$
for fixed $0<\eta<1$. The proof uses a recent bilinear
estimate of Hughes. We compare the Cram\'er and
Heath-Brown approximations to the prime weight by varying
one prime factor of the modulus. A Fourier estimate for
dilations then treats all the rectangles, including the
errors from rounding the ends of the progressions.
\end{abstract}

\tableofcontents
\clearpage
\section{How many rectangles can we test?}\label{sec:results}

A progression of modulus $q$ near $X/\sqrt{\log X}$ has
room for about $\sqrt{\log X}$ terms below $X$. Its expected
number of primes in a fixed reduced class is usually much
smaller than one. In fact, for a fixed nonzero integer $a$,
almost all these progressions contain no prime greater than
$a$ below $X$. Yet if we group the moduli by omitting the
identities of a bounded number of small prime factors, we
can test the expected count even on a growing number of
intervals. How much freedom can we allow in choosing the
moduli and the intervals within each group?

For $q$ of order $Q$ write $M=X/Q$. Consider a plot with
horizontal coordinate $q$ and vertical coordinate $p$.
The points under consideration lie on the lines
\[
                       p=a+mq,\qquad 1\le m\le M+O_a(1).
\]
On a horizontal interval of length $Q/(8M)$ each of the
first $M/4$ lines moves by at most $Q/32$. Consequently a
rectangle of height $Q/2$ over this interval can isolate
any one of these lines. For odd $q$, half the lines
give only even numbers. The parity of $q$ will always
be visible. Thus, with about $M$ subdivisions of each
axis, we can identify a region of positive reference
mass supporting no primes. Our main result proves a
converse for arbitrary disjoint rectangles, with no
requirement that the subdivisions form a grid.

\subsect{The discrepancy}
Fix $a\in\ZZ\setminus\{0\}$. An asterisk on a sum over
$q$ imposes $(q,a)=1$. For an interval $I\subseteq(0,X]$
let $\pi(I)$ count the primes in $I$, and put
\[
 d_q(I)=
     \sum_{\substack{p\in I,\ p>a\\p\equiv a\bmod q}}1
                         -\frac{\pi(I)}{\ph(q)} ,
\]
where $p$ denotes a prime. We use $p>a$ to ensure that the
quotient $(p-a)/q$ is positive. If $a$ itself is prime,
counting it in every progression would add a point in
every column, already detectable in the interval $(a-1,a]$.

Write $\OO(q)$ for the observation of a modulus, specified
below. Given a set $S$ of moduli, an integer $R\ge1$ and
a multiplicative function $f$ with $|f|\le1$, put
\begin{equation}\label{eq:norm}
 \cD_R(S;f)=\frac{1}{\pi(X)}\sum_o
     \sup_{\cI_o}\sum_{B\times I\in\cI_o}
       \left|\st_{\substack{q\in S\cap B\\ \OO(q)=o}}
                          f(q)d_q(I)\right|.
\end{equation}
For each $o$ the family $\cI_o$ consists of at most $R$
pairwise disjoint rectangles $B\times I\subseteq
(0,\infty)\times(0,X]$ with interval sides.
The choices for different $o$ are independent.
A convenient convention throughout is to take intervals
open on the left and closed on the right. The results
also hold with individual choices of endpoints. The
function $f$ is common to the sum and may depend on $X$.
In particular $q^{it}$ and Dirichlet characters of any
conductor are allowed.

\subsect{The groups of moduli}
Write $L=\log X$ and $\ell=\log L$. Fix $0<\theta<1/2$,
a constant $C>0$ and an integer $K\ge1$. Use the intervals
of primes
\begin{equation}\label{eq:bands}
   \BP_j=(\exp\lambda_j,\exp(2\lambda_j)]\cap\PP,\qquad
   \lambda_j=2^j C\ell,\quad j\ge0,\quad
                               2\lambda_j\le L^\theta/2 .
\end{equation}
An integer hits $j$ if it has a prime divisor in $\BP_j$.
Call it typical if it hits at least $4K$ indices, and
exceptional otherwise. Keep each exceptional $q$
separately by setting $\OO(q)=(\star,q)$.

For typical $q$, let $J$ be the set of its first $4K$
hits in increasing order. Of the residues $0,1,2,3$
modulo four take the first containing at least $K$
members of $J$. Select the first $K$ members in that
residue. In each selected interval remove one copy of
its least prime divisor of $q$. If $b$ is the product
of those $K$ primes, set $\OO(q)=(J,q/b)$.

\Needspace{6\baselineskip}
The spacing by four fits the estimate used in
Section~\ref{sec:hughes}. Notice that the whole cofactor
is visible, including the other prime factors in the
selected intervals. If the least prime occurs twice,
one copy is still visible. The product removed is
at most $\exp(L^\theta)$ by geometric summation.
The constants can be large. In particular we make no
claim about the first value of $X$ for which a typical
modulus occurs.

\begin{thm}\label{th:main}
Fix $H,\eps>0$. One can choose
$\theta,C,K$, depending only on $a,H,\eps$, so
that the following holds uniformly for
\[
  X^{0.49}\le Q\le X,\qquad 1\le R\le L^H,\qquad M=X/Q.
\]
Write $S_Q=(Q,2Q]\cap\ZZ$, $h=1+\log M$,
$V=M/\sqrt R$ and
\[
           \psir(v)=\frac{(1+\lp v)^5}{v},\qquad
           \lp v=\max(0,\log v) \quad(v>0).
\]
For a weight $f$ put
\begin{equation}\label{eq:defect}
    \df(f)=\exp\left(-\sum_{\exp(\sqrt L)<p\le X}
                                \frac{1-|f(p)|}{p}\right).
\end{equation}
For all the weights in \eqref{eq:norm},
\begin{equation}\label{eq:upper}
 \cD_R(S_Q;f)\ll_{a,H,\eps}
    \frac{L^\eps\df(f)}{\sqrt L\min(h,\sqrt L)}
       +\min\left(\df(f),\psir(V)\right).
\end{equation}
In the other direction,
\begin{equation}\label{eq:lower}
      \cD_R(S_Q;1)\gg_{a,H}\min(1,1/V).
\end{equation}
If $M\to\infty$ and $R/M^2\to\infty$, then
\begin{equation}\label{eq:limit}
      \cD_R(S_Q;1)\ \longrightarrow\ 2\ca\log 2,\qquad
 \ca=\frac{\ph(|a|)}{|a|}\prod_{p\nmid a}
                              \left(1+\frac1{p(p-1)}\right).
\end{equation}
\end{thm}

For $\eps<1/2$ it follows that $\cD_R(S_Q;1)\to0$ if
and only if $R=o(M^2)$, and the same criterion holds
for $\sup_f\cD_R(S_Q;f)$. For instance, for
$Q=X/\sqrt L$ the criterion is $R=o(L)$.
There is also a range in which the bounds identify
the power of $V$ in the discrepancy. For a fixed
$\delta>0$, take $\eps<\delta$. When
$1\le V\le L^{1/2-\delta}$, the first term of
\eqref{eq:upper} is $o(1/V)$, and
\[
         V^{-1}\ll\cD_R(S_Q;1)\ll (1+\log V)^5/V .
\]
For longer progressions the first term of
\eqref{eq:upper} can dominate the estimate.
The upper bound restricts to any subinterval of $S_Q$ by
intersecting each base with that interval. The lower
bound uses the full interval, including moduli above
$X$ if $2Q>X$. The constant $0.49$ serves to overlap
the classical range.

There is a different answer if we keep every modulus
separately. When $M\to\infty$ and $M=o(L)$ we will see
in Section~\ref{sec:separation} that
\begin{equation}\label{eq:individual}
    \frac1{\pi(X)}\st_{q\in S_Q}|d_q((0,X])|
                             \ \longrightarrow\ 2\ca\log 2 .
\end{equation}
Thus a single test per individual modulus can give the
entire mass in \eqref{eq:limit}.

\Needspace{6\baselineskip}
\subsect{One budget over all large moduli}
\begin{thm}\label{th:end}
Fix $H>0$ and $0<\eta<1$. Use
Theorem~\ref{th:main} with $\eps$ sufficiently small
in terms of $\eta$. For $1\le R\le L^H$ put
\[
 Y=X\exp(-L^{1-\eta}),\quad 1\le U\le X/Y,\quad
                           S=(Y,X/U]\cap\ZZ .
\]
Then
\begin{equation}\label{eq:end}
     \cD_R(S;1)= 2\ca\lp(\sqrt R/U)+O_{a,H,\eta}(1),
\end{equation}
and the same formula holds for $\sup_f\cD_R(S;f)$.
For $U\ge\sqrt R$ we have
\begin{equation}\label{eq:enddecay}
   \sup_f\cD_R(S;f)\ll_{a,H,\eta}
                       \psir(U/\sqrt R)+L^{-\eta/4}.
\end{equation}
The two discrepancies tend to zero precisely when
$U/\sqrt R\to\infty$.
\end{thm}
The budget of $R$ rectangles is available once for each
observation on all of $S$. In particular, with $U=1$
the coefficient of $\log R$ is $\ca$. A separate
choice on each dyadic interval of moduli would give
the same formula to bounded error.

\subsect{When the exceptional moduli give the main term}
Even with few rectangles, keeping exceptional moduli
separately carries a cost. We can evaluate it when
the number $M/L$ of primes expected per modulus on
average is small compared with the budget.

Let $\mathcal E_Q$ be the set of exceptional moduli in
$S_Q$, and $b_X$ the number of intervals in \eqref{eq:bands}.
Put
\begin{equation}\label{eq:rho}
    \rho_X=2^{-b_X}\sum_{j=0}^{4K-1}\binom{b_X}j
                   \asymp \ell^{4K}L^{-\theta}.
\end{equation}
The integer $b_X$ matters in an asymptotic formula.
Indeed $2^{b_X}\asymp L^\theta/\ell$, and adding a
single interval would change $\rho_X$ by a factor
tending to $1/2$.

\begin{thm}\label{th:exclimit}
With the choices in Theorem~\ref{th:main}, if
$M\to\infty$ and $M=o(RL)$, then
\begin{equation}\label{eq:exclimit}
       \cD_R(\mathcal E_Q;1)\sim 2\ca(\log 2)\rho_X .
\end{equation}
If also $\psir(V)=o(\rho_X)$, then
\begin{equation}\label{eq:fullrho}
     \cD_R(S_Q;1)\sim\sup_f\cD_R(S_Q;f)
                         \sim 2\ca(\log 2)\rho_X .
\end{equation}
In both formulas one may replace $1$ by any unimodular
multiplicative weight, uniformly in that weight.
\end{thm}

For instance, \eqref{eq:fullrho} applies to $R=1$
and $M=L^{3/4}$. It is a different regime from
$R=1$ and $M=L^{1/4}$, when the construction on
the first few lines gives a larger error than
\eqref{eq:exclimit}. The evaluation of the exceptional
part uses only classical estimates. The passage to
\eqref{eq:fullrho} uses Hughes's theorem.

\Needspace{13\baselineskip}
\subsect{Multiplicative weights on the moduli}
The factor $\df(f)$ is one for every unimodular weight.
It measures a restriction on the support or size of $f$
on primes outside the intervals \eqref{eq:bands}.
\begin{cor}\label{cor:weighted}
With the choices of Theorem~\ref{th:main},
\begin{equation}\label{eq:sum}
 \sum_{2^j\le X,\ j\ge0}
       \cD_R(S_{2^j}\cap[1,X];f_j)
          \ll_{a,H,\eps} L^\eps\sup_j\df(f_j)
\end{equation}
for arbitrary multiplicative $|f_j|\le1$. In particular,
if $\sum_{\exp(\sqrt L)<p\le X}(1-|f(p)|)/p\ge\delta\ell$
for a fixed $\delta>0$, then
\[
  \sup_{B,I}\left|\st_{\substack{q\le X\\q\in B}}f(q)d_q(I)\right|
                       \ll_{a,\delta} \pi(X)L^{-\delta/2}.
\]
Here $B,I$ are single intervals with $I\subseteq (0,X]$.
\end{cor}

For example, the last condition holds for some $\delta>0$
if $f$ vanishes on the primes in a fixed reduced residue
class, with no restriction beyond $|f|\le1$ on higher
prime powers. Even for $|f|=1$, \eqref{eq:upper} gives
$O(L^{-1+\eps})$ on each dyadic interval with
$X^{0.49}\le Q\le X^{1-\delta}$ for fixed $\delta>0$.
Taking $\eps$ sufficiently small, the left side of
\eqref{eq:sum} restricted to $q\le\sqrt X\exp(L^{1-\eta})$
is $o(1)$ for fixed $0<\eta<1$, by summing
\eqref{eq:upper} from the Bombieri--Vinogradov range.
The absolute value in \eqref{eq:norm} is outside a
sum of moduli. Neither this conclusion nor the results
near $X$ supply a level of distribution above $1/2$
for the primes in the sense of Elliott and Halberstam
\cite{EH}.

\section{Relation to earlier estimates and plan of proof}\label{sec:context}

\subsect{The fixed class}
The distribution of primes for a fixed class and large
moduli has been studied by Bombieri, Friedlander and
Iwaniec \cite{BFI,BFIII} and Maynard \cite{MayI},
among others. A useful distinction is between conditions
on the factors of a modulus, weights on those factors
and the point at which one takes absolute values.
For example, Li \cite[Theorem~1.1]{LiMulti} considers
products of two divisors in prescribed ranges with
several kinds of weights. The estimates there seek
savings of arbitrary logarithmic order. Here the factors
we remove have product $X^{o(1)}$, the remaining cofactor
may still determine the tests, and our errors for the
full set of moduli have a different scale. The mean
square over all reduced classes and the variation over
partitions of the counting interval, as in Lewko and
Lewko \cite[Theorems~4 and~5]{LLBH}, also lead to a
different problem. We keep $a$ fixed and take a first
absolute moment after grouping.

There are limitations on the distribution of primes
for moduli close to $X$, including the oscillations
studied by Friedlander and Granville \cite{FG}. The
obstruction in \eqref{eq:individual} has a particularly
simple source. A reference mass spread across almost
empty columns is nearly singular with respect to the
actual count. The lower bound \eqref{eq:lower} involves
a second effect. Even after we combine many columns,
the positions of the possible points are constrained
by the lines $p=a+mq$.

\subsect{Selecting prime factors of a shift}
For the factorization of $p-a$, the approach to prime
predecessors in \cite{OpenAIPredecessors} has led to
estimates in which some prime factors carry special
weights and a bounded function of the remaining cofactor
is allowed. For the M\"obius function at shifted primes
see L\"u, Wang and Wu \cite{LuWW} and Lichtman
\cite{Lichtman}. Karalis and Cleveland
\cite{KCmarks,KC} exploit selections of prime divisors.
By \cite[Theorem~1.1]{KC}, up to $X^{1-\delta}$ for
fixed $\delta>0$, almost all individual moduli in a
dyadic interval have relative error $O(L^{-1/2+\eps})$
with an exceptional set smaller than the interval by
any fixed power of $L$. Bansemer and Breyer
\cite[Theorem~4.1]{BB} study the distribution of primes
under a bilinear hypothesis. See also their short interval
version \cite[Theorem~2.1]{BBmore}. In their work on
shifted primes \cite[Theorem~9.8 and Remarks~9.10--9.11]{BB}
they discuss hiding the identities of the factors in
a bounded number of intervals and testing the integers
which remain fully visible. Their latter observation
motivated our study of the exceptional moduli in
Theorem~\ref{th:exclimit}.
Here the integer being observed is a divisor $q$ of
$p-a$. Within each selected interval we keep all but
one occurrence. In \cite[Sections~3 and~4]{QL},
one occurrence of the least prime in each selected
interval is removed from the quotient $(p-a)/q$.
This leaves the modulus itself fully visible.

Our proof starts with the second estimate of
Hughes \cite[Theorems~12 and~36]{Hughes}. We first
select primes of the \emph{modulus}. Only on the
remaining moduli do we select from the quotient.
As a result, when $Q=X^\alpha$ with fixed
$1/2\le\alpha<1$, the main error after grouping
contains two factors of order $L^{-1/2+\eps}$,
one from each unsuccessful selection. Hughes's
Theorem~5 with a divisor bound of order two already
gives the scale $XL^\eps$ for comparing the von
Mangoldt function with a sieve weight against a
multiplicative function bounded by $\tau(n-a)$
in the shifted variable. Our test can restrict the
divisors separately, group them by their remaining
factors, and choose different intervals of the primes
in each group. Our only recent input needed for the
proof is the stated estimate of Hughes, a preprint.
The constants inherited from it can be ineffective.

\subsect{A progression with very few terms}
Write
\[
  \Lambda_z(n)=\prod_{r\le z}\left(\frac r{r-1}\ind_{r\nmid n}\right),
   \qquad
  F_z(q)=\prod_{\substack{r\le z\\r\mid q}}\frac r{r-1},
\]
where $r$ runs over primes. For $(q,a)=1$ the mean of
$\Lambda_z(qm+a)$ over $m$ modulo the product of the
primes up to $z$ is $F_z(q)$. The estimate from Hughes
allows the Cram\'er approximation $\Lambda_z$ with
$z=L^B$ for large fixed $B$. For $M=\sqrt{\ell}$ even
the number of $m$ for which this approximation is nonzero
is usually zero on an individual modulus. We must
continue to group the moduli when evaluating it.

The Heath-Brown approximation \cite[p.~47]{HB} is
\begin{equation}\label{eq:HB}
  H_D(n)=\sum_{d\le D}\frac{\mu(d)}{\ph(d)}c_d(n),
      \qquad c_d(n)=\sum_{b\in(\ZZ/d\ZZ)^\times} e(bn/d),
      \qquad e(t)=\exp(2\pi i t).
\end{equation}
We take $c_1(n)=1$. Krause, Mousavi, Tao and
Ter\"av\"ainen \cite[Proposition~4.7]{KMTT} compare
these two approximations against polynomial phases.
See also Fornal et al.\ \cite[Sections~1--3]{FF} for
the Heath-Brown approximation and the Gowers $U^3$ norm.
We need the comparison against a function depending on
a divisor of $n-a$ and on its factorization.

To see the distinction, take $q=pw$ with one selected
prime $p>z$ and hold $m$ fixed. The weights on $p$
can be arbitrary. On expanding a second moment in $w$,
the terms of denominator $d$ in the remainder of
\eqref{eq:HB} pair only with terms of the same
denominator after removal of factors dividing $m$.
Their correlation contains the factor
\[
                        \frac{c_d(a(p-p'))}{\ph(d)^2}.
\]
It is small on average over the two primes, even when
we sum absolute values of the correlations. This gives
an error $O(\sqrt{\log(2D)/D})$ in the normalized
comparison.

\subsect{Why a second coordinate matters}
For fixed $q$ and an interval of primes, replacing the
number of positions on its progression by the length
divided by $q$ costs up to one. Summing this bound for
$R$ rectangles gives an error of order $R/M$, too
large in the range $M\ll R\ll M^2$. The same loss
occurs if we sum periods of the terms of
\eqref{eq:HB} for each $q$ separately.

In Section~\ref{sec:dilations} we treat both problems on
the continuous scale $x=q/Q$. In logarithmic coordinates
the small periods lead to multipliers of the form
\[
              \frac1T\sum_{m\asymp T}e(\alpha m)(m/T)^{i\xi}.
\]
The area of a rectangle and the number of endpoints
in its vertical section give complementary bounds.
We use a translated dyadic grid on the horizontal
axis to obtain an estimate for a common weight
in $L^2$. The loss from the number of rectangles
is then only $\sqrt R$, up to logarithms in
$M/\sqrt R$. Section~\ref{sec:cutoff} proves the
comparison of the two approximations.

The $L^2$ norm matters in Section~\ref{sec:periods}.
There we spread the prime $p$ in short cells on its
own scale, keeping the same density for all $w$.
In the frequencies of $H_D(pwm+a)$, multiplication
by the inverse of $w$ permutes the units of small
residue rings. A large sieve inequality on the
inverses of the primes controls the mean squares
on the resulting frequencies. This allows us to
sum the costs of all the denominators at a loss
of just two logarithms. In the range of interest
we can take $D=V^2$ and match the lower bound up
to logarithms.

The two selections and the estimates for exceptional
pairs are proved first, in Sections~\ref{sec:hughes}
and~\ref{sec:exceptional}. Section~\ref{sec:assembly}
combines the estimates for the upper bounds.
Section~\ref{sec:separation} proves the lower bounds
and the formula for a common budget. Finally
Section~\ref{sec:individual} evaluates the contribution
from exceptional moduli.

\section{Selecting factors of the modulus and the quotient}\label{sec:hughes}

For a function $G(q,m)$ write
\begin{equation}\label{eq:kernel}
 \normt{G}=\frac1X\sum_o\sup_{\cI_o}
   \sum_{B_1\times I\in\cI_o}
   \left|\st_{\substack{q\in S_Q\cap B_1\\\OO(q)=o}} f(q)
          \sum_{\substack{m\ge1\\qm+a\in I}}G(q,m)\right|.
\end{equation}
We keep $f$ implicit. A restriction on the pairs will
be indicated by an indicator multiplying $G$.
Throughout the proof we can take $m\le 2M$ for the
pairs in \eqref{eq:kernel}. We keep the notation $B_1$
for the base of a rectangle when $B$ denotes the
exponent in $z=L^B$.

\subsect{Input}
We record the exact form used of the second bound in
\cite[Theorem~12]{Hughes} with the starts in
\cite[Theorem~36]{Hughes}. Set the width parameter
$c$ of that paper equal to two. Fix
\[
  0<\theta<1/2,\qquad
  0<\kappa<\min(\theta,(1-2\theta)/3),\qquad A'>0 .
\]
There are an integer $K\ge1$ and constants $B_*,C_*>0$
with the following property. For large $x$ put
$L_x=\log x$ and let $C_*\log L_x\le w_1\le L_x^\kappa$.
Choose any $K$ entries from the list
$w_1,16w_1,16^2w_1,\ldots$ up to $L_x^\theta/2$.
Let $\cA$ consist of the products of one prime
from each interval $(\exp w,\exp(2w)]$ for those
entries. With $\xi(b)=\prod_{p\mid b}\xi(p)$ for any
complex weights $|\xi(p)|\le1$ and
$L_x^{B_*}\le z\le\exp(L_x^{1-\kappa})$, one has
\begin{equation}\label{eq:hughes}
 \sum_{v\ge1}\left|\sum_{\substack{b\in\cA\\ x<bv+a\le 2x}}
         \xi(b)(\Lambda-\Lambda_z)(bv+a)\right|
                       \ll x L_x^{-A'} .
\end{equation}
The shift in the cited theorem is $-a$. We use the
uniformity in the start, the choice of entries and the
weights, as well as the absolute value over $v$.

We may restrict the list in \eqref{eq:bands} by
$2\lambda_j\le U$ for any $U\le L^\theta/2$.
The selection from this shorter list uses the same $K$.
For any fixed $D_0>0$ the selected indices work in
\eqref{eq:hughes} throughout $XL^{-D_0}\le x\le X$,
by taking the start $2^i C\ell$ for the selected
residue $i$ modulo four. Indeed $16=2^4$,
$C\ge2C_*$ is enough for the start, and
$L^\theta/2\le L_x^\theta$ for large $X$.
We may take $z=L^B$ with any fixed $B\ge B_*$.

\begin{prop}\label{prop:compare}
Fix $A,H>0$ and $0<\theta<1/2$.
One can choose $K$ and lower bounds for $B,C$ such
that the following holds for all large $X$.
For $q$ use the full list and for $m$ any one shortened
list as above. Write $\cW$ for the pairs with $q$
typical or $m$ typical. Then
\begin{equation}\label{eq:compare}
      \normt{\ind_{\cW}(\Lambda-\Lambda_z)(qm+a)}
                                             \ll L^{-A}.
\end{equation}
The constants may depend on the fixed parameters but
are uniform in the shorter list.
\end{prop}

\begin{proof}
Choose the rectangles and multiply each inner sum by
a complex number of modulus one to remove its absolute
value. We will bound the resulting linear combination
uniformly. Treat first the pairs with $q$ typical, by
selecting from $q$. On the pairs with $q$ exceptional
and $m$ typical select from $m$. In both cases write
the integer in which the choice is made as $bu$, where
$b$ is the product selected. The other integer is $l$.
Thus $n=qm+a=bv+a$ with $v=ul$.

The range $n\le XL^{-D_0}$ costs $O(XL^{-A-2})$
before normalization for $D_0>A+H+8$. Indeed each
$n>a$ occurs for at most $\tau(n-a)$ factorizations,
and both weights are $O(L)$ for large $X$. Dyadically
subdivide the remaining range, letting the lowest
endpoint be between $XL^{-D_0}$ and $2XL^{-D_0}$.
There are $O_{D_0}(1+\ell)$ intervals.

\subsect{Recovering the selection}
The next argument is the least-prime construction of
\cite[Proposition~4.1]{QL}, applied to either integer.
Divide each interval in \eqref{eq:bands} into
$N=\lceil L^{4(A+H)+60}\rceil$ cells of equal
logarithmic length. Take $C>4(A+H)+62$.
The sum of reciprocals in a cell is $O(L/N)$
by comparison with all integers. A collision occurs
if $n-a$ is divisible by two primes of one cell,
possibly equal with their product dividing $n-a$.
Mertens' estimate on the whole intervals shows that
the number of such $n\le X$, $n>a$, is
\[
                 \ll X(1+\ell)L/N+\exp(L^\theta).
\]
Here the second term bounds the total number of pairs
of primes. By Cauchy's inequality with
$\sum_{s\le2X}\tau(s)^2\ll XL^3$ the cost on these
integers, even allowing $L^H$ rectangles and the
weight $O(L)$, is $O(XL^{-A-3})$.

Fix a possible list $J$ of the first $4K$ hits, and
let $J^+$ be the $K$ indices selected by the rule in
Section~\ref{sec:results}. On $u$ require all the
hits of $J\setminus J^+$ and none of the indices
below $\max J$ outside $J$. For each $j\in J^+$
let $i_j(u)$ be the least cell in $\BP_j$ containing
a prime factor of $u$, or $N+1$ if there is none.
For the proposed prime $p_j$ from $\BP_j$ impose
\begin{equation}\label{eq:cell}
                     i(p_j)<i_j(u),
\end{equation}
where $i(p_j)$ is its cell. There is at most one
choice of $J,b$ for each factorization even on a
collision. Away from collisions this gives precisely
the required selection. Thus we may use the rule on
all integers with the error just estimated.

For the selection in $q$, the observation is $(J,u)$,
the other integer is $m=l$, and
$f(q)=f(u)\prod_{p\mid b} f(p)$, since
\eqref{eq:cell} ensures $(u,b)=1$. Coprimality with
$a$ is tested on $u$ for large $X$. In the second
selection the exceptional modulus $q=l$ itself gives
the observation. In both cases, with $J,u,l$ fixed,
we know which rectangles and which complex phases
to use. This is the reason for taking absolute
values at the level of \eqref{eq:norm}.

\subsect{The endpoints can depend on the cofactor}
To apply \eqref{eq:hughes}, the restrictions on $b$
must separate into weights on its prime factors.
For \eqref{eq:cell}, expand the indicator of the
difference $i_j(u)-i(p_j)$ lying in $[1,N]$
on $\ZZ/(2N+1)\ZZ$. A normalized Fourier coefficient
at frequency $r$ with $|r|\le N$ has modulus
$O(1/(1+|r|))$ by geometric summation. The sum of
these majorants is $O(\log(2N))$ per selected index.

For a fixed rectangle, its two interval tests impose
one interval on $b$ once $J,u,l$ are fixed. In the first
selection they are $bu\in B_1$ and $bv+a\in I$. In the
second they are $l\in B_1$ and $bv+a\in I$.
For all possible products $b\in\cA$ put
\[
               r(b)=\sum_{p\mid b}\lfloor X^2\log p\rfloor .
\]
This is strictly increasing with $b$. Indeed
$b\le\exp(L^\theta)\le2X$ and distinct logarithms
are separated by $\gg 1/X$, whereas the total loss
in rounding is at most $K$. An interval in $b$ can
therefore be implemented by two thresholds on $r(b)$.
Use for each comparison a Fourier expansion of a half
interval on the cyclic group of order $\lceil10X^2L\rceil$,
large enough to avoid wraparound of the differences.
Taking the difference of the two expansions costs
$O(L)$ in the sum of absolute majorants. The phase
depending on $r(b)$ factors exactly over $p\mid b$.
The thresholds may depend arbitrarily on $J,u,l$
and on the rectangle index, since their phases go
into the coefficient of $v$.

\subsect{Applying the estimate}
For fixed choices of indices and frequencies, the sums
over $x<n\le 2x$ are now of the form
\[
            \sum_v c(v)
              \sum_{\substack{b\in\cA\\x<bv+a\le 2x}}
                        \xi(b)(\Lambda-\Lambda_z)(bv+a),
                   \qquad |c(v)|\le\tau(v).
\]
In fact $c(v)$ is a sum over $ul=v$, with summands
bounded by one after taking out the Fourier majorants.
The cost of all the choices and majorants, including
rectangles and dyadic intervals, is at most $L^{H+4}$
for large $X$. Indeed $O_K((1+\ell)^{4K}(\log(2N))^K)$
absorbs the lists and cell frequencies, and $K$ is fixed.

Choose $T_0>A+H+20$. For $|c(v)|>L^{T_0}$ use
$|c(v)|\le L^{-T_0}\tau(v)^2$. The total before the
cost of the choices is $O(XL^{8-T_0})$, by summing
$\tau(n-a)^3\le\tau_8(n-a)$ and using the bound
$O(L)$ for the weights. Here $\tau_j$ counts ordered
factorizations into $j$ positive integers. For the other
coefficients apply \eqref{eq:hughes} with
$A'>T_0+A+H+12$. This order was fixed independently
of $K$ and determines the $K$ used in the proof.
The indicated choices prove \eqref{eq:compare}.
\end{proof}

All subsequent applications to $\Lambda$ can discard
the proper prime powers. They have total cost
$X^{-1/2+o(1)}$ in \eqref{eq:kernel}, by the divisor
bound on $n-a$ for each $n>a$.

\section{When neither integer has enough factors}\label{sec:exceptional}

Put
\[
  U_m=\min(h/64,L^\theta/2),\qquad h=1+\log M .
\]
Use the list ending at $2\lambda_j\le U_m$ for every
quotient on the dyadic interval of moduli. An empty
list makes every quotient exceptional. In this section
$C_1$ denotes a positive constant depending on the fixed
parameters, allowed to increase.

\begin{prop}\label{prop:exceptional}
For $B$ sufficiently large and $z=L^B$, we have
\begin{equation}\label{eq:excpair}
 \frac1X
 \st_{\substack{q\in S_Q\\q\ {\rm exceptional}}}|f(q)|
 \sum_{\substack{m\le 2M\\m\ {\rm exceptional}}}
  \left(L\ind_{qm+a\ {\rm prime}}+\Lambda_z(qm+a)\right)
       \ll \frac{(1+\ell)^{C_1}\df(f)}
                      {L^\theta\min(h,L^\theta)} .
\end{equation}
With neither exception required the left side is
$O(\df(f))$. With only the exception on $q$ it is
$O((1+\ell)^{C_1}\df(f)/L^\theta)$.
\end{prop}

The product of two small factors in \eqref{eq:excpair}
will be important when adding errors over the moduli.
For short progressions there is no long interval in $m$
on which to sieve for primes. We always sieve in $q$
first.

\subsect{Two elementary means}
Write $g(n)=n/\ph(n)$. We use
\begin{align}
  \sum_{\substack{m\le2M\\m\ {\rm exceptional}}} g(m)
         &\ll M\frac{(1+\ell)^{C_1}}{\min(h,L^\theta)},
                                      \label{eq:mmean}\\
  \sum_{\substack{q\in S_Q\\q\ {\rm exceptional}}}
                       \frac{|f(q)|}{\ph(q)}
         &\ll \frac{(1+\ell)^{C_1}\df(f)}{L^\theta}.
                                      \label{eq:qmean}
\end{align}
Without the exceptional conditions the bounds are
$O(M)$ and $O(\df(f))$, respectively. Here and below
$g(1)=1$.

For a nonnegative multiplicative $G$ with $G(p^j)\le2$
for $j\ge1$, the elementary mean estimate
\begin{equation}\label{eq:multiplicative}
       \sum_{n\le Y}G(n)
              \ll Y\exp\left(-\sum_{p\le Y}\frac{1-G(p)}p\right)
                    \quad(Y\ge2)
\end{equation}
follows on writing $\log n$ as a sum over the exact
prime powers in $n$. In fact
$\sum_{p^j\le t}j\log p\ll t$ gives
$\sum_{n\le Y}G(n)\log n\ll Y\sum_{u\le Y}G(u)/u$.
Divide by $\frac12\log Y$ for $n>\sqrt Y$. For smaller
$n$ the bound $\sqrt Y\sum_{u\le Y}G(u)/u$ is enough.
The Euler product and Mertens' theorem give
\eqref{eq:multiplicative}.

Allow fewer than $4K$ intervals and forbid all the
primes in the rest. Set $G$ equal to $g$, or to
$g|f|$ for \eqref{eq:qmean}, on the integers satisfying
this restriction and zero otherwise. The factor $g(p)$
on allowed primes costs a bounded factor in
\eqref{eq:multiplicative}. For the list up to $U_m$,
the avoided primes give a factor $O_C(\ell/U_m)$
by Mertens' theorem. Each interval we allow costs
only a constant. All these primes are $\le 2M$ when
the list is nonempty for large $X$. For the full list
up to $L^\theta/2$, the corresponding factor is
$O_C(\ell/L^\theta)$. The condition on $|f|$ at
primes above $\exp(\sqrt L)$ gives the additional
factor $\df(f)$ because $Q\ge X^{0.49}$. The number of
choices of the allowed intervals is $O_K((1+\ell)^{4K-1})$.
This proves both estimates, including the case of
short lists. The unrestricted bounds follow by omitting
the restrictions throughout. We also use
$\sum_{n\le Y}g(n)^2\ll Y$, by expanding $g^2$ in
divisors with local coefficients $(1-1/p)^{-2}-1$.

\subsect{Sieve bounds}
We specify our use of the fundamental lemma, for example
\cite[Theorem~3.6]{Sieve}. If $\rho_r<r$ classes
are excluded modulo each prime $r\le z_1$, with
$\rho_r\le j$ for fixed $j$, the count in an interval
of length $Y$ at level $D_1\ge z_1^2$ is
\begin{equation}\label{eq:sieve}
 Y\prod_{r\le z_1}(1-\rho_r/r)
   \left(1+O_j\big(\exp(-c_j\log D_1/\log z_1)\big)\right)
          +O_j\left(D_1(\log(2D_1))^{j-1}\right).
\end{equation}
Here $c_j>0$. The product condition on sieve densities
follows by Mertens' theorem from
$\rho_r/r\le\min(j/r,j/(j+1))$. The remainder for
squarefree $d$ is at most $\prod_{r\mid d}\rho_r\le\tau_j(d)$.
If some prime excludes all classes the count and product
are zero. We will also use the upper bound with an
individual condition modulo $r^2$, where the density
is the fraction of excluded classes modulo $r^2$ and
the remainder must be calculated anew.

\begin{proof}[Proof of Proposition~\ref{prop:exceptional}]
Fix $m\le2M$ and a choice of fewer than $4K$ allowed
intervals for $q$. Put $W=Q^{1/1000}$. Sieve the
integers $q\in S_Q$ at the primes $3\le r\le W$,
$r\nmid a$. The finitely many omitted primes only
affect the constant.
\begin{enumerate}
\item For $r\nmid m$, exclude $qm\equiv-a\bmod r$.
For the term with $\Lambda_z$ impose this condition
only up to $z$. In the prime term $qm+a>W$.
\item Exclude $r\mid q$ in the forbidden intervals.
\item For each $r>\exp(\sqrt L)$ in the sieve, exclude
$r\parallel q$ with probability $1-|f(r)|$, independently.
\end{enumerate}
For a modulus passing the deterministic tests the
probability of passing the random tests is
$\prod_{\exp(\sqrt L)<r\le W,\ r\parallel q}|f(r)|\ge|f(q)|$.
Excluding valuation one only allows arbitrary values
of $f$ on higher prime powers.

For each choice of exclusions the local density $g_r$
of excluded residues is at most $2/r$. The second and
third tests have disjoint sets of primes and remove
residues disjoint from the first test. Modulo $r^2$
at most $2r$ classes are excluded. The error on a
squarefree product $d$ of sieving primes is therefore
$O(2^{\omega(d)}d)$ by the Chinese remainder theorem,
where $\omega$ counts distinct prime factors.
At level $Q^{1/4}$ the total error is $O(Q^{1/2+o(1)})$.
The upper sieve bound gives a count
\[
                  \ll Q\prod_{r\le W}(1-g_r)+Q^{2/3}
\]
with $g_r=0$ at the unused primes.

Split off the three products by
$1-u-v\le(1-u)(1-v)$ for nonnegative densities.
The first gives $O_a(g(m)/\log W)$ for primes,
or $O_a(g(m)/\log z)$ for $\Lambda_z$. These absorb
the normalizations $L$ and
$\prod_{r\le z}(1-1/r)^{-1}$, respectively. The second
gives $O_C(\ell/L^\theta)$ as above. The expectation
of the third is
\[
       \prod_{\exp(\sqrt L)<r\le W}
           \left(1-(1-|f(r)|)(1/r-1/r^2)\right)\ll\df(f),
\]
since $\sum_{W<r\le X}1/r=O(1)$. Also
$\df(f)\gg L^{-1/2}$ by Mertens' theorem, so the sieve
remainder is negligible. Summing over the allowed
intervals costs a fixed power of $1+\ell$. This proves
the bound $O(Qg(m)(1+\ell)^{C_1}\df(f)/L^\theta)$
at fixed $m$. If $q$ is unrestricted the second
test and the choice of intervals can be omitted,
giving $O(Qg(m)\df(f))$. Now sum by \eqref{eq:mmean}
or its unrestricted version.
\end{proof}

\subsect{Evaluating the model on the exceptional moduli}
We need the following consequence in the same normalization.
For any $A>0$, with $B$ sufficiently large in terms of
$A,H$, we have
\begin{equation}\label{eq:excmodel}
 \normt{\ind_{q\ {\rm exceptional}}
       \left(\Lambda_z(qm+a)-q/\ph(q)\right)}
       \ll \frac{(1+\ell)^{C_1}\df(f)}
                    {L^\theta\min(h,L^\theta)}+L^{-A}.
\end{equation}
For $M\le\exp(C_0\ell^2)$ with $C_0$ fixed, use
Proposition~\ref{prop:exceptional} with no condition on
$m$, and \eqref{eq:qmean} for the constants.
Disjointness counts each term at most once and
$h\ll 1+\ell^2$ is absorbed in the numerator.
For larger $M$, take the sieve level $M^{1/2}$ on $m$
in \eqref{eq:sieve} for each interval at fixed $q$.
There is one forbidden class at $r\nmid q$ and none
at $r\mid q$. For $N$ consecutive positive integers
in $[1,2M]$ this gives
\[
   \sum_m \Lambda_z(qm+a)
     = NF_z(q)\big(1+O(\exp(-c\log M/\log z))\big)
                            +O(M^{1/2}\log(2z)).
\]
Use $F_z(q)=(q/\ph(q))(1+O(L/z))$, since $q\le2X$,
and take $B$ large and then $C_0$ large enough.
This gives $O(L^{-A})$ after summing up to $L^H$
intervals per modulus in \eqref{eq:kernel}. The same
right side as in \eqref{eq:excmodel} bounds the cost
of replacing the number $N$ by the length of the
corresponding real interval of quotients. For small
$M$ use the two positive masses on $[0,2M]$. For
large $M$ use the bound $O(R/M)$ after normalization.

\section{A rectangle estimate for dilations}\label{sec:dilations}

For $x>0$ the numbers $xm$ lie on a lattice of spacing
$x$. We will bound both an oscillatory sum over this
lattice and the difference between its count and its
length estimate. We write $\|\alpha\|_{\R/\ZZ}$ for
distance to the nearest integer.

\begin{thm}\label{th:dilations}
Let $N\ge1$ and let $B_i\times I_i$ be at most $R$
disjoint rectangles in $[1,2]\times(0,N]$. Consider
either of the following two choices of $D(x,I)$ and
$A$, with sums over positive integers.
\begin{align*}
 D(x,I)&=\sum_{xm\in I}e(\alpha m),&
 A&=\|\alpha\|_{\R/\ZZ}^{-1},\qquad \alpha\notin\ZZ,\\
 D(x,I)&=\sum_{xm\in I}1-|I|/x,&
 A&=1 .
\end{align*}
For any $F\in L^2([1,2])$,
\begin{equation}\label{eq:dilation}
  \sum_i\left|\int_{B_i}F(x)D(x,I_i)\dd x\right|
   \ll \|F\|_2 \min\left(N,A\sqrt R(1+\lp(N/\sqrt R))^3\right).
\end{equation}
\end{thm}

For a single rectangle the pointwise error is $O(A)$.
This would give $O(AR)$ in place of the second bound.
The exponent of $R$ in \eqref{eq:dilation} is sharp
up to logarithms. For $\alpha=1/2$, $F=1$ and
$1\ll\sqrt R\le N$, take the first $c\sqrt R$ lines
$y=xm$ with $m$ even, for a small absolute $c>0$.
Divide the horizontal interval into $\lceil\sqrt R\rceil$
equal bases. Above a base with left endpoint $x_0$,
intervals of height $1/2$ centered at the values
$mx_0$ each isolate the desired integer. The number
of rectangles is at most $R$ and the resulting sum
is $\gg\sqrt R$.

\begin{proof}
Disjointness gives the bound $O(N\|F\|_2)$ by counting
positions and by integration. Assume $N\ge\sqrt R$.
Divide the second axis into intervals $(T,2T]$,
$T=N/2,N/4,\ldots$. The part with $T<\sqrt R$ costs
$O(\sqrt R\|F\|_2)$ by the same count. On each remaining
interval write $t=\log x$ and $s'=\log(y/T)$ for the
coordinates of $(x,y)$, so $y=xm$ means
$s'=t+\log(m/T)$. The clipped rectangles become
disjoint rectangles $J_i\times H_i$ in
$[0,\log 2]^2$. The new weight $F(\exp t)\exp t$
has $L^2$ norm at most $\sqrt2\|F\|_2$.

\subsect{Two translation operators}
Write $v=T/\sqrt R\ge1$ and define
\[
  \cT h(t)=\frac1T\sum_{T/2\le m\le2T}
                    e(\alpha m)h(t+\log(m/T))
\]
in the first case. In the second case take the same sum
with phase one and subtract
\[
           \frac1T\int_{T/2}^{2T}h(t+\log(u/T))\dd u .
\]
This covers all positions in the clipped rectangles.
For any $|\epsilon_i|\le1$ we will show that
\begin{equation}\label{eq:localop}
   \norm{\sum_i\epsilon_i\ind_{J_i}\cT\ind_{H_i}}_2
                                \ll A(1+\log v)^2/v .
\end{equation}
By duality, restoring the factor $T$ will give
$O(A\sqrt R(1+\log v)^2\|F\|_2)$ on this part of
the original sum.

On an interval indicator the operator has pointwise
bound $O(A/T)$ by geometric summation or rounding.
For an interval $J$ of length $\Delta$ we have
\begin{equation}\label{eq:localLtwo}
         \|\ind_J\cT h\|_2\ll\sqrt{\Delta+1/T}\,\|h\|_2.
\end{equation}
In fact, apply Cauchy's inequality to the average
and use that a point belongs to $O(T\Delta+1)$
translates $J+\log(m/T)$ by spacing. For the integral
part apply Cauchy's inequality and change variable
in $u$.

\subsect{Two bounds for a frequency band}
Use the Fourier transform with phase $\exp(-it\xi)$.
Our multiplier $m_{\cT}$ satisfies
\begin{equation}\label{eq:mult}
   |m_{\cT}(\xi)|\ll
     \begin{cases}
         A/T,&|\xi|\le T/A,\\
         |\xi|^{-1/2},&T/A<|\xi|\le T,\\
         \sqrt{|\xi|}/T,&|\xi|>T.
     \end{cases}
\end{equation}
In the first case of the theorem, the phase in cycles
is $\alpha u+(\xi/2\pi)\log(u/T)$. For $|\xi|\le T/A$
its derivative is monotone and stays at distance
$\gg1/A$ from the integers. Apply the first derivative
estimate. For $|\xi|>T/A$ the absolute second derivative
is comparable to $|\xi|/T^2$. The second derivative
estimate gives $O(\sqrt{|\xi|}/T+1/\sqrt{|\xi|})$
after normalization. See \cite[Chapter~2]{GK}.

For the rounding error, the same second derivative
estimate works above $T$ and the normalized integral
is $O(1/|\xi|)$. For $|\xi|\le T$ put
$g(u)=\xi\log(u/T)$. The unnormalized difference
is $O(1)$. Indeed Euler summation gives bounded
endpoint terms and an integral of $ig'(u)\exp(ig(u))$
against the centered sawtooth function. Expand the
latter in its Fourier series in $L^2$ on the finite
interval. At any frequency $k\ne0$ the derivative
$g'(u)+2\pi k$ is monotone of modulus $\gg |k|$
since $|g'|\le2$. The first derivative test and
the bounded variation of $g'$ give $O(1/|k|)$
for the integral. The Fourier coefficient contributes
a further $O(1/|k|)$. This proves \eqref{eq:mult}.

For $h$ a sum of $r$ disjoint interval indicators
with coefficients bounded by one we have
\begin{equation}\label{eq:jumps}
       \int_{|\xi|\ge Y}|\widehat h(\xi)|^2\dd\xi
                                    \ll r/Y\qquad(Y>0).
\end{equation}
Indeed $\|h(\cdot-u)-h\|_2^2\ll r|u|$ by the measure
near the endpoints. Use Plancherel and average on
$0\le u\le1/Y$. The average of $|\exp(iu\xi)-1|^2$
is bounded below by a positive constant for
$|\xi|\ge Y$. We will use both \eqref{eq:jumps}
and the full $L^2$ norm of $h$.

\subsect{Horizontal pieces}
Use the dyadic grid translated by a common $\tau$
uniform on $[0,1]$, at lengths $1,1/2,1/4,\ldots$.
Decompose every $J_i$ up to measure zero into maximal
grid intervals contained in it, at most two of each
length. Pieces of length less than $1/T$ have total
length $O(1/T)$ per original base. The part of the
function on the left of \eqref{eq:localop} due to
them has $L^1$ norm $O(AR/T^2)$ and is bounded in
modulus by a constant. The latter follows since at
each $t$ the vertical intervals are disjoint and
the two underlying positive measures have bounded
mass. Its $L^2$ norm is therefore $O(\sqrt A/v)$.

For each remaining piece $J$ of length $\Delta$ in
$J_i$, take $k\ge0$ such that
$2^k\Delta\le |J_i|<2^{k+1}\Delta$. Fix $k$.
Combine the vertical functions into
$h_J=\sum_i\epsilon_i\ind_{H_i}$ over the occurrences
of this $J$ at the chosen $k$. If $r_J$ is their
number, then
\begin{equation}\label{eq:area}
       \sum_J r_J\le 2R,\qquad
       \sum_J |J|\|h_J\|_2^2\ll 2^{-k}.
\end{equation}
Each base uses at most two pieces at this $k$, and
the vertical intervals above a common piece are
disjoint. Thus the second estimate follows from
the total area of the original rectangles. Both
sums in \eqref{eq:area} include all lengths.

Test the function in \eqref{eq:localop} against a
fixed function $G$ of $L^2(\R)$ norm at most one.
The full pairing is independent of the translation
$\tau$. We may therefore prove an estimate in
expectation over this parameter.

\subsect{Frequencies up to $T$}
The $L^2$ norm of the part of $\cT h_J$ at
$|\xi|\le T$ is
\[
        \ll\min\left(\sqrt{A/T}\,\|h_J\|_2,\ A\sqrt{r_J}/T\right).
\]
For the first bound combine \eqref{eq:mult} with
the trivial bound $O(1)$ on the multiplier. For
the second apply \eqref{eq:mult} up to $T/A$
using $\|h_J\|_2\ll\sqrt{r_J}$, and above $T/A$
use $\sqrt{A/T}$ with \eqref{eq:jumps} at $Y=T/A$.
At a given $\Delta$, disjointness gives
$\sum_{|J|=\Delta}\|\ind_J G\|_2^2\le1$. By Cauchy's
inequality and \eqref{eq:area} the cost of this
length at $k$ is at most a constant times
\[
                 A\min\left(2^{-k/2}(\Delta T)^{-1/2},1/v\right).
\]
The sum over $k$ and lengths $\Delta\ge1/T$ is
$O(A(1+\log v)^2/v)$. Indeed, if $\Delta T\asymp2^j$
and $j+k=l$, there are $O(1+l)$ terms at most
$O(A\min(2^{-l/2},1/v))$.

\subsect{Frequencies above $T$}
Take $s=T,2T,4T,\ldots$ and write $h_{J,s}$ for the
part of $h_J$ supported in Fourier space on
$s<|\xi|\le 2s$. For the interval $3J$ with the
same center as $J$ and three times its length,
\eqref{eq:localLtwo}, \eqref{eq:mult} and
\eqref{eq:jumps} yield
\begin{align}
  \|\ind_{3J}\cT h_{J,s}\|_2&\ll B_{J,s},\notag\\
  B_{J,s}&=\min(\sqrt\Delta,\sqrt s/T)\,
              \min(\|h_J\|_2,\sqrt{r_J/s}).                       \label{eq:band}
\end{align}
On $2^{l+3}J$ we may use $O(2^{l/2}B_{J,s})$
for $l\ge0$. The localization in \eqref{eq:localLtwo}
is useful precisely at the high frequencies for which
the derivative bound is too large.

Fix $\beta=s/(\Delta T^2)$ as well as $k$, so
$s$ varies proportionally to $\Delta$. The possible
$\beta$ lie in a geometric progression of ratio two.
Let $P_s$ have a smooth real multiplier $\chi(\xi/s)$
equal to one for $1\le|\xi/s|\le2$ and zero outside
$1/2\le|\xi/s|\le4$. We claim
\begin{equation}\label{eq:orth}
   \E_\tau\sum_{\substack{\Delta T\ge1\\s=\beta\Delta T^2\ge T}}
      \ \sum_{|J|=\Delta}\|P_s(\ind_J G)\|_2^2\ll 1.
\end{equation}
We may extend the sum to all the grid intervals at
each length. For $\ind_J P_sG$ use disjointness at
fixed length and bounded overlap in frequency between
lengths. It remains to estimate the commutator
$P_s(\ind_JG)-\ind_J P_sG$.

By Cauchy's inequality with the integrable kernel
weight $s|\check\chi(su)|$, the expected sum of the
squared norms of the commutators at length $\Delta$
is bounded up to a constant by
\[
   \int_{\R} s|\check\chi(su)|\int_{\R}|G(t-u)|^2
       \E_\tau\sum_{|J|=\Delta}
          |\ind_J(t-u)-\ind_J(t)|^2\dd t\dd u
                   \ll\frac1{s\Delta}.
\]
In fact the inner expectation is at most
$2\min(1,|u|/\Delta)$, since $\tau$ is uniform
modulo $\Delta$. This is where the translation
allows us to use just the $L^2$ norm of $G$.
No independence between lengths is required.
Summing by $\sum_{\Delta T\ge1}1/(\Delta T)\ll1$
proves \eqref{eq:orth}.

\subsect{Spatial restriction after projection}
In the pairing with $\cT h_{J,s}$ we can replace
$\ind_J G$ by $P_s(\ind_J G)$ since the multiplier
is one on the band. On $3J$ the expected cost for
these $k,\beta$ is, by \eqref{eq:orth} and Cauchy's
inequality,
\begin{equation}\label{eq:cost}
        \ll\sup_\tau\left(\sum_J B_{J,s}^2\right)^{1/2},
            \qquad s=\beta |J|T^2\ge T .
\end{equation}
The projection extends outside $3J$. On the region
at distance between $2^l\Delta$ and $2^{l+1}\Delta$
from $J$, its $L^2$ norm is
$O((2^l\Delta s)^{-2}\|\ind_JG\|_2)$ by the decay
of the convolution kernel and Young's inequality.
The other factor has norm $O(2^{l/2}B_{J,s})$ there
by \eqref{eq:band} with an enlarged interval.
Summing over $l\ge0$ and using
\[
    \sum_\Delta(\Delta s)^{-4}
          \sum_{|J|=\Delta}\|\ind_JG\|_2^2\ll1
\]
gives the bound \eqref{eq:cost} for the exterior
as well.

\subsect{Summing the bands}
The two choices of bounds in each minimum of
\eqref{eq:band} give, using \eqref{eq:area},
\[
  \left(\sum_J B_{J,s}^2\right)^{1/2}
      \ll
      \begin{cases}
       \min(1/v,\sqrt\beta\,2^{-k/2}), & 0<\beta\le1,\\
       \min(1/(v\sqrt\beta),2^{-k/2}), &\beta>1 .
      \end{cases}
\]
For the first line the sum over $k,\beta$ is
$O((1+\log v)^2/v)$ as in the low frequencies.
For $\beta>1$ the sum over $k$ is
$O((1+\log(v\sqrt\beta))/(v\sqrt\beta))$, summable
over these $\beta$ at the required cost. All frequency
decompositions can first be made with finitely many
bands and then passed to the limit in $L^2$, using
the summable bounds. This proves \eqref{eq:localop}.
Summing it with the factor $T$ over the
$O(1+\log(N/\sqrt R))$ remaining intervals of the
second axis proves \eqref{eq:dilation}.
\end{proof}

\section{Truncating the Ramanujan expansion}\label{sec:cutoff}

We return to integer moduli. For the rest of the proof
take $B>H+10$ sufficiently large and
$C>100(B+H+10)$, respecting all earlier lower bounds.
Write $z=L^B$, $\Pi=\prod_{r\le z}r$ and recall
$H_D$ from \eqref{eq:HB}. The expansion
\begin{equation}\label{eq:complete}
    \Lambda_z(n)=\sum_{d\mid\Pi}\frac{\mu(d)}{\ph(d)}c_d(n)
\end{equation}
follows by multiplication of the local factors
$1-c_r(n)/(r-1)$. For $1\le D\le z$, all squarefree
$d\le D$ divide $\Pi$. The question is whether
the remaining terms can be discarded in
\eqref{eq:kernel}. We prove a bound uniform even for
a single value of the quotient before summing in $m$.

\begin{prop}\label{prop:truncate}
Let $\cG$ be the set of typical moduli. For $1\le D\le z$ we have
\begin{equation}\label{eq:truncate}
      \normt{\ind_{q\in\cG}(\Lambda_z-H_D)(qm+a)}
                                        \ll \sqrt{\frac{\log(2D)}{D}}.
\end{equation}
Here and below we suppress dependence on the other
fixed parameters.
\end{prop}

The argument for this proposition and the next section
only requires that $K$ be fixed. In particular it works
for a selection of one prime using the first four hits
in \eqref{eq:bands}.

\subsect{Varying one prime}
Fix $m\ge1$. Write $q=pw$ with $p>z$ prime and put
\[
  K_m(p,w)=(\Lambda_z-H_D)(pwm+a),\qquad
  G_*(m)=\prod_{r\mid m}
                \left(1+\frac{\sqrt r\,|c_r(a)|}{r-1}\right).
\]
Since $|c_r(a)|=1$ for $r\nmid a$, expansion in divisors
gives
\begin{equation}\label{eq:Gmean}
                      \sum_{m\le2M}G_*(m)\ll_a M .
\end{equation}
Write $\E_w$ for the mean over a complete residue
system modulo $\Pi$, with no coprimality condition.

\begin{lem}\label{lem:cov}
For primes $p,p'>z$,
\begin{equation}\label{eq:cov}
 \E_w K_m(p,w)K_m(p',w)=
    \sum_{\substack{d\mid\Pi\\(d,m)=1}}
        U_m(d)^2\,\frac{c_d(a(p-p'))}{\ph(d)^2},\qquad
 U_m(d)=\sum_{\substack{e\mid(m,\Pi)\\ed>D}}
                     \frac{\mu(e)c_e(a)}{\ph(e)} .
\end{equation}
\end{lem}

\begin{proof}
Write each denominator of the remainder of
\eqref{eq:complete} uniquely as $ed$ with $e\mid m$
and $(d,m)=1$. The factor at $e$ is independent of
$p,w$. For each $d$, the frequencies in $w$ of
$c_d(pwm+a)$ are primitive modulo $d$ as $(pm,d)=1$.
Thus products with two different remaining denominators
have mean zero. At a common $d$, the frequency $b$ in
the first Ramanujan sum pairs with $-bp/p'\bmod d$
in the second. Summing over units gives $c_d(a(p-p'))$,
using invariance under multiplication by $-1/p'$.
The identity includes $d=1$ and the diagonal $p=p'$.
\end{proof}

For the next lemma take $L^C\le T\le X^{0.01}$,
$X^{0.47}\le W\le X$ and an interval $J\subseteq(T,2T]$
of length $b\ge T^{9/10}$.

\begin{lem}\label{lem:second}
Uniformly for $|\xi(p)|\le1$,
\[
 \frac1W\sum_{W/2<w\le2W}
       \left|\sum_{p\in J}\xi(p)K_m(p,w)\right|^2
       \ll \left(\frac b{\log T}\right)^2
                            G_*(m)^2\frac{\log(2D)}{D}.
\]
\end{lem}

\begin{proof}
First work on the complete residue system.
For $1\le t\le b$, the number of ordered pairs of
primes in $J$ with $p-p'=t$ is
\begin{equation}\label{eq:pairs}
          \ll \frac{b}{(\log T)^2}\,\frac{t}{\ph(t)} .
\end{equation}
Indeed, sieve $u$ and $u+t$ on the intersection of
their two intervals of admissible $u$. Use
\eqref{eq:sieve} at level $b^{1/2}$ with primes up to
$b^{1/100}$. A prime $r\nmid t$ excludes two classes
and $1-2/r\le(1-1/r)^2$. At $r\mid t$ one factor
$r/(r-1)$ restores the missing class. Neither prime
being counted can be below the sieve limit.

For every squarefree $d$,
\begin{equation}\label{eq:ramabs}
       \sum_{1\le t\le b}\frac{t}{\ph(t)}|c_d(at)|
                                   \ll_a b\,2^{\omega(d)} .
\end{equation}
To verify this, use $|c_r(at)|=1+(r-2)\ind_{r\mid t}$
for $r\nmid a$. The primes of $a$ cost a bounded factor.
Expand over $l\mid d$ and apply
$\sum_{t\le b,\,l\mid t}g(t)\ll bg(l)/l$ by
submultiplicativity of $g(t)=t/\ph(t)$. The local
factor is $1+(r-2)/(r-1)\le2$. Thus the sum of
$|c_d(a(p-p'))|$ over distinct pairs is
$O_a((b/\log T)^2 2^{\omega(d)})$, independently
of the size of $d$.

It follows from \eqref{eq:cov} that the total cost
off the diagonal is bounded by a constant times
\[
  \left(\frac b{\log T}\right)^2
        \sum_{d\mid\Pi}\frac{2^{\omega(d)}}{\ph(d)^2}
         \left(\sum_{\substack{e\mid(m,\Pi)\\ed>D}}
                     \frac{|c_e(a)|}{\ph(e)}\right)^2 .
\]
For $Y\ge1$ we have
$\sum_{d>Y}\mu^2(d)2^{\omega(d)}/\ph(d)^2\ll\log(2Y)/Y$.
Indeed \eqref{eq:multiplicative} applies with the
same proof to $\mu^2(d)2^{\omega(d)}g(d)^2$, whose
values at prime powers are at most eight. Its sum
to $t$ is $O(t\log(2t))$, which gives the claim
by dyadic summation. By the triangle inequality
in the weighted Euclidean norm in $d$, the square
root of the last sum over $d\mid\Pi$ above is
\[
   \ll \sqrt{\frac{\log(2D)}{D}}
        \sum_{e\mid(m,\Pi)}\frac{\sqrt e\,|c_e(a)|}{\ph(e)}
   \le \sqrt{\frac{\log(2D)}{D}}\,G_*(m)
\]
up to an absolute constant. For $e>D$ we used the
convergence of the whole series in $d$.

On the diagonal use $|U_m(d)|\le G_*(m)$ and
$\sum_{d\mid\Pi}1/\ph(d)\ll\log(2z)$. The cost
is $O(G_*(m)^2 b\log(2z)/\log T)$ by
Brun--Titchmarsh \cite[Theorem~2.7]{Sieve}.
This is admissible since $D\le L^B$ and $T\ge L^C$.

It remains to pass from the complete system to
$W/2<w\le2W$. For each $p,p'$, the sum of the product
divided by $W$ equals $3/2$ times the complete mean
up to $O(\exp(-c_BL/\ell))$. We verify this before
summing over the primes.
\begin{itemize}
\item For the product of two $\Lambda_z$ use
\eqref{eq:sieve} at level $W^{1/3}$ with at most
two forbidden classes at each prime. If one condition
is impossible both means vanish.
\item For $\Lambda_z$ against a term of $H_D$ of
denominator $d$, we can take $d$ squarefree and
hence $d\mid\Pi$. Fix $w\bmod d$. This fixes the term and the conditions at primes dividing $d$.
On each allowed class use \eqref{eq:sieve} at level
$W^{1/3}$ on the remaining primes after substituting
$w=dj+c$. This gives exactly the corresponding
conditional complete mean as the main term.
\item For two terms of $H_D$, count on a period of
length at most $D^2$. The terms individually have
modulus at most one.
\end{itemize}
In the first two estimates the constants in front of
the sieve weights are $O(\log^2(2z))$ and the number
of terms and classes is at most a fixed power of $L$.
They are absorbed by the given error, with a possible
decrease of $c_B>0$. This proof avoids estimating a
remainder for the entire period $\Pi$. The total error
after expanding the square is negligible since
$D\le L^B$ and $G_*(m)\ge1$.
\end{proof}

\subsect{Allowing the intervals to vary}
Let $G\subseteq(W/2,2W]$ be a set of at most $\alpha W$
integers, $0<\alpha\le2$. For each $w$ choose at most
$R$ disjoint intervals $I_i(w)$ in $(T,2T]$. We claim
\begin{equation}\label{eq:vary}
 \sum_{w\in G}\sup_{\{I_i\}}\sum_i
      \left|\sum_{p\in I_i(w)}\xi(p)K_m(p,w)\right|
       \ll \frac{WT}{\log T}\sqrt\alpha\,
                        G_*(m)\sqrt{\frac{\log(2D)}{D}}.
\end{equation}
Partition $(T,2T]$ into $N_1=\lceil2RD^2\rceil$
equal cells. Their length is at least $T^{9/10}$
by the choice of $C$. Sum over the whole cells
individually by Cauchy's inequality in $w$ and
Lemma~\ref{lem:second}. The cost $N_1$ cancels
against the length of the cells in the square root
of the second moment.

At most $2R$ cells are cut. Even if several endpoints
are in the same cell $J$, the total cost of its
disjoint pieces is at most
\[
       \sum_{p\in J}|K_m(p,w)|
           \le\left|\sum_{p\in J}K_m(p,w)\right|
                              +2D\#(J\cap\PP).
\]
Here we used $\Lambda_z\ge0$ and $|H_D|\le D$.
Use Lemma~\ref{lem:second} with $\xi=1$ on all cells
for the first term. For the second, keep only the
cut cells and use Brun--Titchmarsh. The result is
admissible since $RD/N_1\le1/D$. This proves
\eqref{eq:vary}.

\subsect{Summation over the possible selections}
\begin{proof}[Proof of Proposition~\ref{prop:truncate}]
Take absolute values in the sum over $m$ as well
and fix $m\le2M$. For a typical $q$ take $p$ from
the first of the $K$ selected intervals in increasing
order, of index $j$, and put $w=q/p$. The cost from
$p\mid w$ is $O(QL^{-C}(D+\log(2z)))$ at this $m$,
by counting multiples of $p^2$ up to $2Q$. For fixed
$j,w$, the list of hits of $q$ is that of $w$ with
$j$ added if needed. This determines whether $j$
is the first selected index. The test on $p$ is
now that $p\in\BP_j$ and that it is strictly below
every prime of $\BP_j$ dividing $w$. The other
selected primes and the observation are determined
by $w,j$. We have $f(q)=f(w)f(p)$, and coprimality
with $a$ is tested on $w$.

Cover $\BP_j$ by dyadic intervals $(T,2T]$ starting
at $\exp(\lambda_j)$. Use the last dyadic interval
in full, imposing the end of the band on the test in
$p$. For $W=Q/T$ the stated bounds on $T,W$ hold. The
conditions on $p$, including $pw\sim Q$,
$pw\in B_1$ and $pwm+a\in I$, give disjoint intervals
in $p$ for each fixed $m,w$. Moreover, $w$ has fewer
than $4K$ hits among the indices below $j$. By the
proof of \eqref{eq:qmean} with just these earlier
intervals, the number of such $w$ in $(W/2,2W]$ is
\begin{equation}\label{eq:earlier}
                      \ll_K W (1+j)^{4K-1}2^{-j}.
\end{equation}
Indeed, avoiding all earlier intervals gives a
factor $O(2^{-j})$ by Mertens' theorem. We may
therefore use \eqref{eq:vary} with the smaller of
two and a constant times $(1+j)^{4K-1}2^{-j}$ for
$\alpha$. We have $\sum_T 1/\log T\ll1$ within
each $\BP_j$. The sum of $\sqrt\alpha$ over $j$
converges. This bounds the sum at each $m$ by
$O(QG_*(m)\sqrt{\log(2D)/D})$. Summation by
\eqref{eq:Gmean} proves the proposition.
\end{proof}

\section{Short periods and the passage to integrals}\label{sec:periods}

We have reduced the prime weight to periods at most
$D$ on typical moduli. A single modulus still gives
too few positions to sum each period on every rectangle.
We will use the prime factor $p$ of the preceding
section a second time. We spread it into a density
which works simultaneously for the other factors $w$
and for all the tests. This common density will allow
a mean square over $w$ after applying
Theorem~\ref{th:dilations}.

\subsect{A large sieve bound}
Write $\cU_s=(\ZZ/s\ZZ)^\times$, with $\cU_1=\{0\}$.
For $s>1$ let $\bar p$ denote inversion modulo $s$
in an expression with denominator $s$. We take
the phase with denominator one to be one.

\begin{lem}\label{lem:large}
Let $T$ be sufficiently large. Let $J\subseteq(T,2T]$ have length $b\ge T^{9/10}$
and $1\le D\le T^{1/100}$. Then
\begin{equation}\label{eq:largesieve}
 \sum_{s\le D}\sum_{h\in\cU_s}
       \left|\sum_{p\in J} z_p e(h\bar p/s)\right|^2
       \ll \log(2D)\frac{b}{\log T}\sum_{p\in J}|z_p|^2
\end{equation}
for arbitrary complex coefficients on the primes in $J$.
\end{lem}

\begin{proof}
We first need the small conductor range of the large
sieve on primes, in the dual form
\begin{equation}\label{eq:dual}
 \sum_{p\in J}\left|\sum_\chi a_\chi\chi(p)\right|^2
                          \ll\frac b{\log T}\sum_\chi|a_\chi|^2 ,
\end{equation}
where $\chi$ runs over primitive characters of conductor
at most $D$, including conductor one. We give the
short argument with Selberg weights, as in
\cite[Section~4, (4.2)--(4.4)]{Sieve}. Put $E=T^{1/10}$ and
\begin{align*}
 G&=\sum_{s\le E}\frac{\mu^2(s)}{\ph(s)},&
 Y(s)&=\frac{\mu(s)}{G\ph(s)},\\
 \lambda_d&=d\sum_{\substack{s\le E\\d\mid s}}\mu(s/d)Y(s),&
 \omega_E(n)&=\left(\sum_{\substack{d\le E\\d\mid n}}\lambda_d\right)^2 .
\end{align*}
Grouping integers by their radical gives
$G\ge\sum_{n\le E}1/n$, since the reciprocal sum on
integers of radical $s$ is $1/\ph(s)$ for squarefree
$s$. We have $\lambda_1=1$ and $|\lambda_d|\le d$
by $|\mu|=\mu^2$. By inversion on multiples,
$\sum_{s\mid d,\,d\le E}\lambda_d/d=Y(s)$ for $s\le E$.
Hence
\[
  \sum_{d,e\le E}\frac{\lambda_d\lambda_e}{[d,e]}
   =\sum_{s\le E}\ph(s)
          \left(\sum_{\substack{s\mid d\\d\le E}}\lambda_d/d\right)^2
   =1/G
\]
by $(d,e)=\sum_{s\mid(d,e)}\ph(s)$, where $[d,e]$
is the least common multiple. In particular
$\sum_{n\in J}\omega_E(n)=b/G+O(E^4)$.

Majorize the left of \eqref{eq:dual} by the sum over
all integers of $J$ with weight $\omega_E$, which
is one on the primes there. The diagonal fits the
bound by the last mean. For two distinct primitive
characters their product with one conjugated is,
on multiples of $[d,e]$, either identically zero or
of mean zero in a period of length at most $D^2$
in the quotient variable. This follows from
uniqueness of the inducing primitive character.
Thus each pair off the diagonal costs $O(E^4D^2)$
after summing over $d,e$. There are $O(D^2)$
characters, so by Cauchy's inequality the cost is
$O(E^4D^4\sum_\chi |a_\chi|^2)$, admissible here.

Let $P$ be the least common multiple of the positive
integers up to $D$. On the units modulo $P$, expand
\[
             \sum_{s\le D}\sum_{h\in\cU_s}
                            c_{s,h} e(h\bar u/s)
\]
in characters. Each term factors through the units
modulo $s$, so the characters occurring have
conductor at most $D$. By Parseval on the units and
the permutation $u\mapsto\bar u$, the sum of their
squared coefficients is at most
\[
       \frac P{\ph(P)}\frac1P
              \sum_{u\bmod P}\left|
                  \sum_{s\le D}\sum_{h\in\cU_s}c_{s,h} e(hu/s)\right|^2
                     \ll\log(2D)\sum_{s,h}|c_{s,h}|^2 .
\]
Indeed the reduced fractions are distinct and
$P/\ph(P)\ll\log(2D)$. All primes in $J$ are units
modulo $P$, so the primitive characters can be used
there. Apply \eqref{eq:dual} and dualize to obtain
\eqref{eq:largesieve}.
\end{proof}

\subsect{The mean of a short period}
For $q$ coprime to $a$ define
\[
 F_D^*(q)=\sum_{\substack{d\le D\\d\mid q}}
                                 \frac{\mu^2(d)}{\ph(d)} .
\]
This is the mean of $H_D(qm+a)$ in $m$ over complete
periods, since the frequencies in $c_d$ are primitive
and $c_d(a)=\mu(d)$ for $d\mid q$. For $q=pw$ with
$p>z\ge D$, write each squarefree $d$ as $tn$ with
$t\mid w$, $(n,w)=1$. The terms with $n=1$ give
precisely $F_D^*(q)$. For the others,
$c_t(pwm+a)=\mu(t)$ and
$c_n(pwm+a)=c_n(m+a\bar w\bar p)$. Therefore
\begin{align}
 H_D(qm+a)-F_D^*(q)
   &=\sum_{\substack{2\le n\le D\\(n,w)=1}}
        a_n(w)\sum_{j\in\cU_n}
                   e(jm/n)e(ja\bar w\bar p/n),\label{eq:short}\\
 a_n(w)&=\frac{\mu(n)}{\ph(n)}
              \sum_{\substack{t\mid w\\t\le D/n}}\frac{\mu^2(t)}{\ph(t)},
       \qquad |a_n(w)|\le g(w)/\ph(n).\notag
\end{align}
In particular the density on the primes will only
have to carry phases in their inverses.

\begin{prop}\label{prop:periods}
Put $V=M/\sqrt R\ge1$. For $1\le D\le z$ we have
\begin{equation}\label{eq:periods}
 \normt{\ind_{q\in\cG}(H_D(qm+a)-F_D^*(q))}
         \ll \frac{(1+\log V)^3\log^2(2D)}{V}+L^{-B}.
\end{equation}
For $q\in S_Q$ write
\[
   E_q(I)=\sum_{\substack{m\ge1\\qm+a\in I}}1
                      -\int_0^\infty\ind_I(qu+a)\dd u .
\]
Then the rounding errors satisfy
\begin{equation}\label{eq:round}
  \frac1X\sum_{o\ {\rm typical}}\sup_{\cI_o}
   \sum_{B_1\times I\in\cI_o}
       \left|\st_{\substack{q\in S_Q\cap B_1\\\OO(q)=o}}
                    f(q)F_z(q)E_q(I)\right|
                         \ll \frac{(1+\log V)^3}{V}+L^{-B}.
\end{equation}
\end{prop}

\begin{proof}
Use $q=pw$ as at the end of Section~\ref{sec:cutoff}.
Fix the first selected index $j_0$ and $T<p\le2T$
with $W=Q/T$. The contribution from repeated primes
$p\mid w$ in \eqref{eq:periods} is $O(DL^{-C})$
after summing over the choices and normalizing.
For $p\nmid w$ we have $f(q)=f(p)f(w)$. For each
admissible $w$ the observation is fixed and the test
that $p$ be smaller than all prime factors of $w$
in the same interval is a restriction on the
horizontal base. It already rules out $p\mid w$.

\subsect{One density for all the cofactors}
Take $u=p/T$, $x=q/Q=uw/W$. Use a common grid in
$u\in[1,2]$ consisting of
$S=\lceil L^{2B+H+6}\rceil$ equal cells, with endpoints
assigned to a single cell. Unlike $x$, the variable
$u$ is independent of $w$. Put
$\xi(p)=f(p)\ind_{p\in\BP_{j_0}}$. All restrictions
depending on $w$ are imposed on the horizontal bases.
For $s\le D$ and $b\in\cU_s$ put
\[
  Z_{s,b}(u)=\frac{S\log T}{T}
     \sum_{\substack{T<p\le2T\\p/T\ {\rm in\ the\ cell\ of}\ u}}
                  \xi(p)e(b\bar p/s).
\]
Since $T/S\ge T^{9/10}$ and $D\le T^{1/100}$,
Lemma~\ref{lem:large} and Brun--Titchmarsh give
\begin{equation}\label{eq:totalenergy}
              \sum_{s\le D}\sum_{b\in\cU_s}\|Z_{s,b}\|_2^2
                                            \ll\log(2D),
\end{equation}
with norms on $[1,2]$. In fact the estimate holds
pointwise before integration.

Translate $I$ by $-a$ and divide by $Q$, and divide
the base by $Q$. Intersect with the horizontal
conditions on $p$ for the selection and with
$[1,2]\times(0,2M]$. This preserves disjointness.
In the variable $u$ replace the discrete measure of
each phase in \eqref{eq:short}, weighted by $\xi(p)$,
by the corresponding density $(T/\log T)Z_{s,b}(u)$.
For each fixed rectangle and $m$ its test in $u$ is
an interval. Only its endpoint cells can incur an
error. There are $O(T/(S\log T))$ primes in such a
cell by Brun--Titchmarsh. For each of the original
denominators $d\le D$ the sum of the moduli of the
coefficients of its phases is at most one. Thus
the cost at $w$ is $O(DRMT/(S\log T))$. This
argument applies to intervals with either endpoint
convention.

\subsect{Averaging the permutation}
For $2\le n\le D$, $(w,n)=1$ and $j\in\cU_n$, let
$Z(n,j,w)=Z_{s,b}$ where $b/s$ is the reduction of
$ja\bar w/n$ modulo one. Here $s=n/(n,a)$, possibly
one. Define $Z_n^2=\sum_{b\in\cU_s}\|Z_{s,b}\|_2^2$.
We have
\begin{equation}\label{eq:permutation}
 \frac1W\sum_{\substack{W/2<w\le2W\\(w,n)=1}}
              \|Z(n,j,w)\|_2^2\ll_a \frac{Z_n^2}{n},
 \qquad
                 \sum_{2\le n\le D}Z_n^2\ll_a\log(2D).
\end{equation}
For the first inequality there are $O(W/n)$
representatives of each class and at most $(n,a)$
preimages of any $b$ among the units modulo $n$.
For the second, there are at most $\tau(|a|)$
denominators $n$ giving the same $s$. Apply
\eqref{eq:totalenergy}. The change of density from
$u$ to $x$ costs at most an absolute factor in
$L^2$, since $1/2<w/W\le2$.

Let $G$ denote the admissible cofactors $w$, of number
at most $\alpha W$ as in \eqref{eq:earlier}. By
Cauchy's inequality,
\begin{equation}\label{eq:coefficientmean}
 \frac1W\sum_{\substack{w\in G\\(w,n)=1}}
      g(w)\|Z(n,j,w)\|_2 \ll_a \alpha^{1/4} Z_n/\sqrt n .
\end{equation}
Indeed $\sum_{w\le2W}g(w)^4\ll W$ by expansion in
divisors as for the second moment in
Section~\ref{sec:exceptional}.

Apply Theorem~\ref{th:dilations} with $N=2M$ to
each frequency $j/n$ of \eqref{eq:short} for a fixed
$w$, \emph{before} averaging in \eqref{eq:coefficientmean}.
This order allows the rectangles to vary with $w$.
In units of
\[
        \frac{T}{\log T}\, W \sqrt R (1+\log V)^3 ,
\]
the total cost after summing over $w$ is at most a
constant times
\begin{align*}
 \alpha^{1/4}\sum_{2\le n\le D}
        \frac{Z_n}{\sqrt n\,\ph(n)}
                    \sum_{j\in\cU_n}\frac1{\|j/n\|_{\R/\ZZ}}
 &\ll \alpha^{1/4}
       \left(\sum_{2\le n\le D} Z_n^2\right)^{1/2}
       \left(\sum_{n\le D}\frac{g(n)^2\log^2(2n)}n\right)^{1/2} \\
 &\ll_a \alpha^{1/4}\log^2(2D).
\end{align*}
Here we used the harmonic sum over $j$, followed by
\eqref{eq:permutation} and $\sum_{n\le Y}g(n)^2\ll Y$.
The sum of $\alpha^{1/4}$ over $j_0$ converges by
\eqref{eq:earlier}, and $\sum_T1/\log T\ll1$ within
each interval. The same sums for the endpoint error
cost $O(DR/S)$ after normalization. Since $WT=Q$
and $X=QM$, this proves \eqref{eq:periods}.

\subsect{Rounding}
For \eqref{eq:round} we have $F_z(q)=F_z(w)$,
since $p>z$. Use the same argument with only
the constant density index $0/1$. The cell endpoint
estimate applies also for each real $u'$ in $(0,2M]$,
so integration over $u'$ gives the same bound as
summation over $m$. Use the second case of
Theorem~\ref{th:dilations} and sum $F_z(w)$ on $G$
by Cauchy's inequality and $F_z(w)\le g(w)$.
The repeated primes contribute $O(L^{-C}\log(2z))$.
This proves \eqref{eq:round}.
\end{proof}

\subsect{Evaluation on typical moduli}
For $1\le D\le z$,
\[
  \frac1Q\sum_{q\in S_Q}(F_z(q)-F_D^*(q))
     \le 2\sum_{d>D}\frac1{d\ph(d)}
                                   \ll 1/D
\]
by the mean bound for $g$. The summands on the left
are nonnegative by expansion over squarefree divisors.
Disjointness bounds the cost of this change in
\eqref{eq:kernel} by the same order, without a
factor $R$. For $V\ge1$ put $D=\min(V^2,z)$.
Propositions~\ref{prop:truncate} and~\ref{prop:periods}
give
\begin{align}
 \normt{\ind_{q\in\cG}(\Lambda_z(qm+a)-F_z(q))}
 &\ll\sqrt{\frac{\log(2D)}{D}}+
       \frac{(1+\log V)^3\log^2(2D)}{V}+L^{-B}\notag\\
 &\ll \psir(V)+L^{-3},                                         \label{eq:typmodel}
\end{align}
where $B$ has been taken sufficiently large. The
same bound covers \eqref{eq:round}. This is valid
over the full range of $M$, including the transition
as $M$ grows past $\sqrt R$.

\section{Upper bounds for prime counts}\label{sec:assembly}

\begin{proof}[Proof of \eqref{eq:upper}]
We make the choices for $0<\eps<1/4$, decreasing
the requested exponent first if necessary. Choose $\theta<1/2$
so that $1-2\theta<\eps/2$. Apply
Proposition~\ref{prop:compare} with $A>20+2H$
and with the shortened list of
Section~\ref{sec:exceptional}. This fixes $K$.
Choose $B$ sufficiently large for all the model
estimates and then $C$ sufficiently large for the
selection and for the cells of
Sections~\ref{sec:cutoff} and~\ref{sec:periods}.
In particular the saving in \eqref{eq:hughes}
does not have to pay for a power of $L$ depending
on $K$ or $B$.

Write
\[
  \mathcal B=\frac{(1+\ell)^{C_1}\df(f)}
                       {L^\theta\min(h,L^\theta)} .
\]
We first work with the logarithmic prime weight
$\Lambda'(n)=(\log n)\ind_{n\in\PP}$ for $n\ge1$.
By \eqref{eq:compare}, Proposition~\ref{prop:exceptional}
and the bound on prime powers,
\begin{equation}\label{eq:step1}
             \normt{(\Lambda'-\Lambda_z)(qm+a)}
                                  \ll \mathcal B+L^{-A}.
\end{equation}
For the pairs on which neither selection was possible,
we used disjointness to count each positive mass at
most once. We can suppose $V=M/\sqrt R\ge1$ for now.
On typical moduli \eqref{eq:typmodel} replaces
$\Lambda_z(qm+a)$ by $F_z(q)$, and \eqref{eq:round}
replaces the count of quotient positions by the
real length. On exceptional moduli use
\eqref{eq:excmodel} and its rounding bound.

For clarity, restrict all the intervals to
$[X^{1/4},X]$. No position with positive integer
quotient is lost. For the restricted intervals the
real length in the quotient variable is $|I|/q$.
Also $F_z(q)/q=(1+O(L/z))/\ph(q)$, a relative cost
paid only once per modulus because the intervals
at that modulus are disjoint. Thus the bound in
\eqref{eq:step1} remains valid with an additional
$O(\psir(V)+L^{-3})$ when we use the main term
$|I|/\ph(q)$ in place of the sum of $\Lambda_z$.

All these estimates hold with every interval
intersected with $[y,X]$ for any common
$X^{1/4}\le y\le X$. Linearize the absolute values
and sum by parts with $1/\log n$. Its maximum and
total variation are $O(1/L)$. Changing the outside
normalization from $X$ to $\pi(X)$ absorbs this
factor. The prime number theorem with a classical
remainder replaces $\int_I \dd t/\log t$ by $\pi(I)$
at a cost $O(L^{-3})$ in the new normalization, even
with $R\le L^H$ intervals, since
$\sum_{q\in S_Q}1/\ph(q)\ll1$. The omitted primes
below $X^{1/4}$ in the reference give a negligible
error. We have proved
\[
  \cD_R(S_Q;f)\ll \mathcal B+\psir(V)+L^{-3}.
\]
The term $\mathcal B$ is at most the first term of
\eqref{eq:upper} up to a constant by the choice
of $\theta$. That same term absorbs $L^{-3}$ since
$\df(f)\gg L^{-1/2}$.

For all $V$ there is also a bound $O(\df(f))$ by
using the unrestricted estimates of
Proposition~\ref{prop:exceptional} for the prime count
and \eqref{eq:qmean} for the reference. This gives
the stated minimum and proves \eqref{eq:upper}.

We record the stronger conclusion for the typical
groups alone. The comparison \eqref{eq:compare}
on these groups holds for all quotients, so the term
$\mathcal B$ is absent. Thus
\begin{equation}\label{eq:typalone}
  \cD_R(S_Q\setminus\mathcal E_Q;f)\ll \psir(V)+L^{-3}
                                               \qquad(V\ge1).
\end{equation}
\end{proof}

\subsect{A residue condition on the omitted primes}
We record a further freedom in \eqref{eq:upper}. Assign
to every prime in \eqref{eq:bands} an element of an
arbitrary finite abelian group. On typical moduli one
may require the product of the labels of the removed
primes to equal a single value chosen separately in
each rectangle of each observation. The constant in
\eqref{eq:upper} is independent of the group.
Indeed one may first choose the rectangles, values and
phases. Expand every equality using the uniform average
over the same character group. For each character,
extend its values on the prime labels to a completely
multiplicative function $\chi$ of modulus one. For
$q=bu$ the factor $\chi(b)=\chi(q)\overline{\chi(u)}$
can be put in $f(q)$ and the phase of the observation.
For exceptional $q$ we can undo the factor $\chi(q)$
since $q$ is known. The character of the chosen value
goes into the phase of the rectangle. The quantity
$\df(f)$ is unchanged. Averaging proves the assertion.
It permits, for example, a single prescribed class
of the product modulo an integer coprime to all the
selected primes. There is no sum of errors over all
values of this class.

\begin{proof}[Proof of Corollary~\ref{cor:weighted}]
For $q\le X^{0.49}$ we may bound the error by summing
the individual absolute values, using the maximal
Bombieri--Vinogradov theorem with a saving increased
to cover $R$ intervals. In fact for any fixed $A>0$
and sufficiently large $B_0$ it gives
\[
 \frac R{\pi(X)}\sum_{q\le\sqrt X L^{-B_0}}^*
                       \sup_I|d_q(I)|\ll L^{-A}.
\]
For clarity even a fixed endpoint version of
Bombieri--Vinogradov \cite[Chapter~17]{IK} suffices.
Apply it to the von Mangoldt count at the positive
points of an equal grid of $\lceil L^{A+H+6}\rceil$
parts of $[0,X]$, increasing the saving and $B_0$
to cover all these points. By monotonicity of the
count, interpolation against $y/\ph(q)$ costs at
most the mesh times $\sum_{q\le X}1/\ph(q)\ll L$
before the factor $R$ and normalization. Proper powers
with $n\ne a$ cost $X^{1/2+o(1)}$ at this stage by
the divisor bound on $|n-a|$. The fixed small terms
cost $O_a(\sqrt X)$. Partial summation, the prime
number theorem and subtraction of two endpoints
give the assertion.

For larger dyadic intervals sum \eqref{eq:upper}.
There are $O(L)$ such intervals and
\[
              \sum_Q\frac1{\min(h,\sqrt L)}\ll\ell+\sqrt L.
\]
Use the bound $\df(f_j)$ in the minimum if $M$
is less than a sufficiently large fixed power of
$L$. There are $O_H(\ell)$ such terms.
Above this power the other bound is $O(L^{-3})$.
This proves \eqref{eq:sum}, since $\sup_j\df(f_j)
\gg L^{-1/2}$. For a single interval of moduli take
$\eps=\delta/2$, restrict all bases accordingly and
sum the estimates. The possible term $q=1$ costs
$O_a(1)$ before normalization.

For the assertion following the corollary concerning
$q\le\sqrt X\exp(L^{1-\eta})$, start the summation
at $\sqrt X L^{-B_0}$, using the classical estimate
just given below it. There are now only $O(L^{1-\eta})$
remaining dyadic intervals, each costing
$O(L^{-1+\eps})$. Dyadic intervals meeting an endpoint
may be intersected with the required range. This
proves the assertion for $\eps<\eta$.
\end{proof}

\subsect{Summing the last dyadic intervals}
For the parameters of Theorem~\ref{th:end} sum from
the upper end of $S$, taking $M=2U,4U,8U,\ldots$,
with the final interval clipped. The first term
of \eqref{eq:upper} costs
\[
          \ll L^{\eps-1/2}(\ell+L^{1/2-\eta})
                        \ll L^{-\eta/4}
\]
for $\eps$ sufficiently small in terms of $\eta$.
If $U\ge\sqrt R$ the second term sums on this geometric progression
to $O(\psir(U/\sqrt R))$. This proves
\eqref{eq:enddecay}. For $U<\sqrt R$ the same argument
up to $X/\sqrt R$ costs $O(1)$. We evaluate the rest
by comparing the two positive masses.

\section{Separating the two masses}\label{sec:separation}

For a set $S$ of moduli write
\[
  A(S)=\st_{q\in S}\frac1{\ph(q)},\qquad
  P(S)=\frac1{\pi(X)}\st_{q\in S}
                \sum_{\substack{a<p\le X\\p\equiv a\bmod q}}1 .
\]
Disjointness gives $\cD_R(S;f)\le A(S)+P(S)$.
For $T\ge2$,
\begin{equation}\label{eq:mass}
       \st_{q\le T}\frac1{\ph(q)}=\ca\log T+c'_a+o(1).
\end{equation}
Indeed expand $q/\ph(q)=\sum_{d\mid q}\mu^2(d)/\ph(d)$
and put $q=dk$. For $(d,a)=1$ use
\[
   \sum_{\substack{k\le T/d\\(k,a)=1}}\frac1k
         =\frac{\ph(|a|)}{|a|}\log(T/d)+c''_a+O_a(d/T)
\]
by inclusion and exclusion. The series with terms
$(1+\log d)/(d\ph(d))$ converges, giving the constant
and the claimed error. In particular
$A(S_Q)=\ca\log2+o(1)$. By \eqref{eq:upper} at $R=1$
with the choices made for $\eps<1/4$,
$P(S_Q)=A(S_Q)+o(1)$ whenever $M\to\infty$.

\subsect{Keeping every modulus}
If in addition $M=o(L)$, at most
$O(\pi(X))=o(Q)$ moduli have a prime greater than $a$
in the indicated class up to $X$, by the bound just
proved for $P(S_Q)$. Their total reference mass is
$o(1)$ by Cauchy's inequality and
$\sum_{q\le2Q}(q/\ph(q))^2\ll Q$. Hence the sum of
the two masses differs from the sum of the individual
absolute discrepancies by $o(1)$ after normalization.
This gives \eqref{eq:individual}.

\subsect{A positive discrepancy at the quadratic scale}
We prove \eqref{eq:lower}. Put $N=\min(M,\sqrt R)$. For bounded $N$, take
the whole base and the interval $(Q/4,Q/3]$.
There is no positive quotient and the reference
gives $\gg_a1/M$ by the prime number theorem at
height $Q$. This suffices since the target is $N/M$.

For large $N$ take $N_0=\lfloor N/8\rfloor$.
Split $(Q,2Q]$ into $8N_0$ equal bases. For each
base of left endpoint $q_0$ and each $1\le m\le N_0$
with $m\equiv a\bmod2$, use the interval
\[
               (a+mq_0-Q/4,\ a+mq_0+Q/4].
\]
The only possible quotient on the base in this interval
is $m$. For odd moduli the corresponding integer is even
and greater than two. We can use the rectangles just
for odd moduli because the observation retains parity.
All the rectangles are disjoint, lie in the prescribed
range and number at most $R$. Each vertical interval
contains $\gg_H Q/L$ primes by the prime number theorem,
uniformly since $Q\ge X^{0.49}$ and $N_0\le L^{H/2}$.
For every modulus coprime to $2a$ there are $\gg N_0$
such intervals. Summing the resulting negative
discrepancies in absolute value gives $\gg_{a,H} N/M$.
The restriction to the first $N_0$ lines is useful even
when $M$ is much larger than $\sqrt R$.

\subsect{Covering all the lines}
For $0<\delta<1/10$ with $\delta\ge L^{-H-1}$
and $M\le L^H$, partition $S_Q$ using
$\lceil M/\delta\rceil$ real bases of equal length.
For each base and every integer $m\le2M$ take the
interval of values $a+mq$ as the real variable $q$
runs over the base, intersected with $(0,X]$.
These intervals are disjoint above a common base
and have lengths at most $2\delta Q$. Add the
intervals of the complement in $(0,X]$. This uses
$O(M^2/\delta)$ rectangles in total. Choose them
identically for all observations. All the actual
points lie in the first family and its total
reference mass is $O_a(\delta)$, since each vertical
interval in it has $O(\delta Q/L)$ primes by the
prime number theorem or Brun--Titchmarsh. Thus if
the number of rectangles is at most $R$,
\begin{equation}\label{eq:cover}
         \cD_R(S_Q;1)\ge P(S_Q)+A(S_Q)-O_a(\delta).
\end{equation}
One sees this by using the positive sign on the
first family and the negative sign on the complement.

When $M\to\infty$ and $R/M^2\to\infty$, choose
$\delta=cM^2/R$ for a sufficiently large absolute
constant $c$. The budget is respected and
$\delta\to0$. Equation~\eqref{eq:cover} proves
\eqref{eq:limit}, completing Theorem~\ref{th:main}.

\begin{proof}[Completion of the proof of Theorem~\ref{th:end}]
By \eqref{eq:enddecay} it remains to evaluate
\eqref{eq:end} when $U<\sqrt R$. The part up to
$X/\sqrt R$ costs $O(1)$, as seen at the end of
Section~\ref{sec:assembly}. Put
$S_1=(X/\sqrt R,X/U]\cap\ZZ$.
For any subinterval $S_2$ of $S_1$ we have
$P(S_2)=A(S_2)+O(1)$ by \eqref{eq:enddecay} with
a single rectangle. Thus the upper bound follows
from
\[
          P(S_1)+A(S_1)=2\ca\log(\sqrt R/U)+O(1)
\]
by \eqref{eq:mass}.

For the other direction we can assume $\sqrt R/U$
is larger than a suitable absolute constant.
Use the complete dyadic intervals with
$M=2U,4U,8U,\ldots$ up to $M\le c_0\sqrt R$,
where $c_0>0$ is small. On each take the construction
of \eqref{eq:cover} with $\delta_M=M/\sqrt R$.
Over all the intervals the number of rectangles is
\[
                  \ll\sum_M M\sqrt R\ll c_0R.
\]
Choose $c_0$ so that this is at most $R$.
The sum of the $\delta_M$ is bounded, so the
reference mass in the rectangles covering the
lines costs $O(1)$ in all. Their dyadic intervals
have union $S_2$ with endpoint ratio comparable
to $\sqrt R/U$. We obtain the lower bound
$P(S_2)+A(S_2)-O(1)=2\ca\log(\sqrt R/U)+O(1)$,
as required.

Finally if $U/\sqrt R$ stays bounded on a subsequence,
the entire interval with $M=2U$ is contained in $S$
on that subsequence for large $X$. By \eqref{eq:lower}
its contribution is bounded away from zero. This and
\eqref{eq:enddecay} give the criterion for convergence.
\end{proof}

\section{The cost of keeping a modulus separately}\label{sec:individual}

\begin{proof}[Proof of Theorem~\ref{th:exclimit}]
We have $M\to\infty$ and may suppose $M\le L^{H+1}$.
Our first task is to compare $A(\mathcal E_Q)$ and
$P(\mathcal E_Q)$ from Section~\ref{sec:separation}.
For the former the chance that $r\mid q$ for a large
prime $r$ in one of our bands is essentially $1/r$.
For the latter, writing $q=(p-a)/m$ with $m$ fixed,
it is $1/(r-1)$. The difference has little effect
even at the scale of the rare patterns defining
$\mathcal E_Q$.

\subsect{Patterns with few hits}
For a set $F$ of indices let $\BP(F)$ be the union
of the corresponding bands \eqref{eq:bands}.
For $i=0,1$ we have
\begin{equation}\label{eq:pattern}
   \prod_{r\in\BP(F)}\left(1-\frac1{r-i}\right)
              =2^{-|F|}(1+O(1/\ell)).
\end{equation}
Indeed, by Mertens' theorem the relative error for
index $j$ is $O(1/\lambda_j)$, summable with this
total error. Fix a pattern of $h_0<4K$ indices to
be hit and forbid all the others. Require all $h_0$
hits by inclusion and exclusion over the additional
bands to be forbidden. The alternating sum of the
main factors $2^{-|F|}$ is $2^{-b_X}$, and the sum
of their absolute values is $3^{h_0}2^{-b_X}$. The
factor $3^{h_0}$ is bounded. Thus summing over all
patterns gives the quantity $\rho_X$ with relative
error $O_K(1/\ell)$. For the two first
moments below use the fundamental lemma at level $X^{1/10}$.
All sieving primes are at most $\exp(L^\theta)$, so its
relative error is negligible.

\subsect{The reference}
For $d\le L^2$, $(d,a)=1$ and $Q\le y\le2Q$,
count $Q<q\le y$ with $(q,a)=1$ and $d\mid q$.
Apply the sieve excluding $r\mid q$ for $r\in\BP(F)$.
All these primes are coprime to $ad$. By inclusion
and exclusion on the divisors of $|a|$ the remainder
for each sieve divisor is $O_a(1)$. Using
\eqref{eq:pattern} with $i=0$ and combining the
patterns, we get
\[
  \#\{q\in\mathcal E_Q:q\le y,\ (q,a)=1,\ d\mid q\}
  =\frac{(y-Q)\ph(|a|)}{d|a|}\rho_X(1+O(1/\ell))
                              +O(X^{1/5}).
\]
Here and below the number of sieve applications for
the patterns is $O_K((1+b_X)^{4K-1})$. Expand
$g(q)=q/\ph(q)$ in divisors as in \eqref{eq:mass}
and use partial summation for the weight $1/q$.
The tail beyond $d=L^2$ costs $O(L^{-2})$ in the
mean. This gives
\begin{equation}\label{eq:AE}
 A(\mathcal E_Q)\sim \ca(\log 2)\rho_X,\qquad
              \st_{q\in\mathcal E_Q}g(q)^2\ll Q\rho_X .
\end{equation}
For the second assertion expand $g^2$ in the same way.
Its divisor coefficients $b(d)$ are supported on
squarefree integers and multiplicative with
$b(r)=(1-1/r)^{-2}-1\ll1/r$ at primes. The tail in
the mean is $O(1/L)$ since $\sum_d b(d)/\sqrt d$
converges.

\subsect{The primes}
Fix $m\le2M$. For a prime $p=qm+a$ in our range,
both $q$ and $m$ are coprime to $a$ since $p>|a|$.
For $(m,a)=1$ start with
\[
       I_m=(a+mQ,a+2mQ]\cap(0,X],\qquad
                         p\equiv a\bmod m,\quad p\in I_m .
\]
On this set $d\mid q$ means $p\equiv a\bmod md$.
Write $\pi(I_m;md,a)$ for the count in this class.
Every $r\in\BP(F)$ exceeds $2M$ and $|a|$ by the choice
of $C$. Thus for products $d$ of distinct such primes
the main term is
\[
               \frac{\pi(I_m)}{\ph(m)}\frac1{\ph(d)} .
\]
For each $m$ the sum of absolute remainders for
$d\le X^{1/10}$ is $O_A(\pi(X)L^{-A})$ for arbitrary
fixed $A>0$ by Bombieri--Vinogradov. Indeed the
moduli $md$ are distinct for this $m$ and at most
$2L^{H+1}X^{1/10}$. This suffices even after summing
over $m$ and all the patterns. Use the fundamental
lemma \cite[Theorem~3.6(b)]{Sieve} with local densities $1/(r-1)$ and
\eqref{eq:pattern} with $i=1$. We obtain
\begin{equation}\label{eq:PE}
 P(\mathcal E_Q) =
   \frac{\rho_X(1+O(1/\ell))}{\pi(X)}
       \sum_{\substack{m\le2M\\(m,a)=1}}\frac{\pi(I_m)}{\ph(m)}
     +O(L^{-2})\sim\ca(\log 2)\rho_X.
\end{equation}
In fact the sum divided by $\pi(X)$ is
\[
   \frac1{\pi(X)}\sum_{a<p\le X}
       \sum_{\substack{(p-a)/(2Q)\le m<(p-a)/Q\\(m,a)=1}}
                                      \frac1{\ph(m)} .
\]
The inner sum is bounded, and for $p\ge X/\sqrt M$
it tends uniformly to $\ca\log 2$ by \eqref{eq:mass}.
The smaller primes have proportion tending to zero.

\subsect{How many points can one column carry?}
Write $N_q$ for the number of primes in the column
of $q$, so $\sum_{q\in\mathcal E_Q}^*N_q=
\pi(X)P(\mathcal E_Q)$. If $M=o(L)$ then only
$o(Q\rho_X)$ of these columns are occupied.
By \eqref{eq:AE} and Cauchy's inequality their
total reference mass is $o(\rho_X)$. One rectangle
per column suffices to attain the sum of the two
masses up to $o(\rho_X)$, as in \eqref{eq:individual}.
This covers in particular the cases $R=1,2$.

For larger $R$ we use
\begin{equation}\label{eq:pairsE}
        \st_{q\in\mathcal E_Q}N_q(N_q-1)
                          \ll Q\rho_X M^2/L^2 .
\end{equation}
Fix distinct $m,m'\le2M$ and allow $h_0<4K$ bands,
forbidding the others. Sieve $qm+a,qm'+a$ on
$Q<q\le2Q$ at the primes $3<r\le Q^{1/1000}$
coprime to $a$, also excluding $r\mid q$ for the
primes of the forbidden bands. By \eqref{eq:sieve}
at level $Q^{1/4}$, the number with both forms prime
is at most a constant times
\[
       \frac{Q\,2^{h_0-b_X}}{L^2}
            g(m)^2g(m')^2g(|m-m'|)^2 + Q^{1/3}.
\]
Indeed, apart from the prime divisors of $mm'(m-m')$
the forms exclude two distinct classes with
$1-2/r\le(1-1/r)^2$. We have allowed for the loss of
both classes at each prime dividing this product.
The extra exclusion in the forbidden bands concerns
a different class and gives the factor from
\eqref{eq:pattern}. Summing over the allowed sets
gives $O_K(\rho_X)$ in place of $2^{h_0-b_X}$ in
the first term. By H\"older's inequality and the
bounded mean of $g^6$, the sum of the three factors
in $g$ over the pairs is $O(M^2)$. This proves
\eqref{eq:pairsE}.

For $R\ge3$ and $N_q\le\lfloor(R-1)/2\rfloor$,
give each counted prime its own interval $(p-1,p]$.
Take also the complementary intervals in $(0,X]$.
This uses at most $R$ rectangles as $q$ is known.
The reference mass in the intervals of the counted
primes totals $o(\rho_X)$ by \eqref{eq:PE} and
$\min_{q>Q}\ph(q)\to\infty$. On the remaining
columns take the whole height. The loss is at most
twice the observed mass there. Since $N_q-1\ge R/4$
on those columns, this mass is
\[
       \ll \frac{Q\rho_X M^2}{R L^2\pi(X)}
            \ll \rho_X\frac M{RL}=o(\rho_X).
\]
Equations \eqref{eq:AE} and \eqref{eq:PE} now give
\eqref{eq:exclimit}. A unimodular factor on an
individual column does not affect its contribution.
The other groups have total cost $o(\rho_X)$ by
\eqref{eq:typalone} under the additional assumption
of \eqref{eq:fullrho}. This proves the theorem.
\end{proof}

\subsect{Assistance and verification}
The accompanying file \texttt{Grouped.lean} proves
the inversion on multiples, the normalization and
bound for the Selberg weights, the evaluation of
their main quadratic form, and the isolation and
parity tests for one line. The file
\texttt{grouped\_checks.py} tests finite examples
of the selections, period calculations, translated
grids, line coverings and exceptional patterns.
These supplements do not verify the analytic
estimates or the external inputs.

OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, bibliography, code and
internal reviews. The proofs are proposed arguments.
No part is claimed to have been verified and understood by a human.

\clearpage
\begingroup
\fontsize{10.35pt}{12.6pt}\selectfont

\endgroup

\end{document}